\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,hyperref,enumitem,array,booktabs}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{problem}{Research Problem}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Hh}{\mathbb H}
\newcommand{\Oo}{\mathbb O}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\op}{\mathbin{\cdot}}
\title{Sequential Effect Algebras:\\
Algebraic Structure, Measurement Composition, Rigidity and Classification}
\author{Joaquim Reizi Higuchi\\[3pt]\small The Open University of Japan, School of Graduate Studies,\\\small Natural and Environmental Sciences, Chiba, Japan\\\small ORCID: \href{https://orcid.org/0009-0006-1392-3770}{0009-0006-1392-3770}}
\date{25 December 2026, v0.6.1; public release}
\begin{document}
\maketitle
\begin{abstract}
Sequential effect algebras augment partial addition with a total
ordered-test product. We present their algebraic structure, embeddings,
morphisms, guarded equation theory, normal decomposition, spectral and
Jordan reconstruction, and composition, with separate chapters on
states, probability, measurement, composites and quantum information.
We distinguish finite carriers from finite-dimensional convex intervals,
and prove the appropriate bounds for linear word observations and finite
matrix disturbance. We incorporate a complete finite-dimensional
Jordan phase classification under prescribed sharp compressions and a
JBW cutoff reconstruction with an explicit additional admissibility test,
from a separately checked unpublished result; arbitrary convex SEAs
remain outside that classification. A concrete correction to a
published preprint's singular-effect time-evolution criterion and a
fixed-dimensional unbounded support-delay example delimit the research
agenda. Eighty specialist primary works are integrated with stated
hypotheses and limitations, not treated as universal characterization
theorems.
\end{abstract}
\noindent\textbf{MSC 2020:} 06C15, 17C65, 81P15, 81P16, 18M05.\\
\textbf{Keywords:} sequential effect algebra; sequential measurement;
Jordan algebra; phase cocycle; effect monoid; instrument; nondisturbance.
\tableofcontents
\section{Historical orientation and the hierarchy of structures}
Sequential effect algebras (SEAs) concern the order of tests, rather than merely the
incompatibility of events. An effect is a possible probability-valued outcome of a
measurement. Its complement and partial sum are independent of the dynamics of the
measurement. The additional product records the effective second test after the first.
The distinction matters even for two finite-dimensional matrices: a positive effect can
be measured by many instruments, each with its own state update. The product selects
one such algebraic update. In particular, the projection lattice, the operator effect
interval, the interval together with a product, and the category of instruments are
four different levels of data.

The original SEA axioms of Gudder and Greechie \cite{GGorig,SEA-GG} provided an
algebraic setting with a total but generally nonassociative product on a partial
addition algebra. Their order and uniqueness theory made clear that state space and
partial addition alone need not determine the product. Subsequent work diversified:
Shen--Wu and Liu--Wu developed spectral phase products
\cite{SEA-SW,SEA-LW}; Gudder--Latr\'emoli\`ere characterized the standard product with
additional physical properties \cite{SEA-GL}; compression and corner universal properties
were used by Westerbaan and Westerbaan \cite{SEA-Universal}; van de Wetering isolated
geometric and compositional axioms forcing Jordan structure \cite{SEA-Three,SEA-Jordan}.
The structural approach culminated in the three-type theorem for normal
SEAs \cite{SEA-Normal}. Spectrality, once treated as automatic in several
settings, needs careful hypotheses; Jen\v{c}ov\'a and Pulmannov\'a
\cite{SEA-Spectral,SEA-SpectralResolution,SEA-Geometry,SEA-SpectralOUS} compare the
different algebraic and geometric frameworks.

This survey treats these results in one language without identifying their
hypotheses. We distinguish the purely algebraic SEA signature (a partial
addition, complement, constants and total product), convex SEAs with scalar
multiplication, normal SEAs with order-theoretic completeness, sequential
product spaces with analytic and geometric assumptions, and concrete matrix
effects with specific quantum instruments. No implication between these
classes is inferred merely from a similar notation for conditional probability.
The fifteen structural chapters are followed by five distinct operational
chapters and a research agenda. The bibliography distinguishes published work,
arXiv versions, and independently checked results whose proofs are reproduced here. This manuscript and included proofs have been approved by the author for public distribution under CC BY 4.0.

\section{Axioms, induced order, and weakened laws}
An effect algebra is a set $E$ with partial binary sum $\oplus$, constants $0,1$,
and a unique complement $a'$ satisfying $a\oplus a'=1$, with associative and
commutative partial addition and $a\oplus1$ defined only for $a=0$. The
associativity axiom includes equivalence of the relevant definedness
conditions. Write $a\le b$ when some $c$ has $a\oplus c=b$; the unique such
$c$ is $b\ominus a$. In particular $a\oplus b$ is defined iff $a\le b'$.
A convex effect algebra additionally carries scalar multiplication by
$[0,1]$, with the usual distributivity, scalar-product and unit axioms.
For a convex SEA we impose homogeneity in both arguments explicitly; this
is not included in the bare signature.
\begin{definition}
An SEA is an effect algebra with total operation $a\circ b$.
Write $a\mid b$ when $a\circ b=b\circ a$. The axioms \emph{S1--S5} are:
\begin{enumerate}
\item If $b\oplus c$ is defined, then $a\circ b\oplus a\circ c$ is defined
and $a\circ(b\oplus c)=(a\circ b)\oplus(a\circ c)$.
\item $1\circ a=a$.
\item $a\circ b=0$ implies $a\mid b$.
\item $a\mid b$ implies $a\mid b'$ and $a\circ(b\circ c)=(a\circ b)\circ c$ for every $c$.
\item If $d\mid a,b$, then $d\mid a\circ b$ and $d\mid a\oplus b$ whenever defined.
\end{enumerate}
\end{definition}
These laws make right input additive, not commutative or associative on all
triples. The conditional axioms cannot be replaced by universal equalities.
In a language with guarded terms, the guards for sums must be checked
recursively.

\begin{proposition}
In every SEA, $a\circ0=0=0\circ a$, $a\circ1=a$, and $L_a:b\mapsto a\circ b$
is monotone with image in $[0,a]$. A sharp effect (one with no nonzero common
lower bound of $a,a'$) is precisely an idempotent for $\circ$.
\end{proposition}
\begin{proof}
Cancellation applied to S1 at $0\oplus0$ gives $a\circ0=0$. S3 gives
$0\circ a=0$, and S4 gives $a\mid1$; S2 then proves the right unit.
If $b\le c$, expand $c=b\oplus(c\ominus b)$ and apply S1, so $L_a$ is monotone
and $L_a(b)\le a$. Since $a\mid a'$, the common value $a\circ a'$ lies under
both $a$ and $a'$. If $a$ is sharp this value vanishes, so S1 gives
$a=a\circ1=a\circ a$. Conversely, if $a\circ a=a$, then $a\circ a'=0$.
For $b\le a,a'$, monotonicity gives $a\circ b=0$ and hence $b\circ a=0$;
also $a'\circ b=0$ since $b\le a$. Then S3 gives $b\circ a'=0$ and S1
forces $b=b\circ1=0$.
\end{proof}
The proof uses no completeness and gives the appropriate algebraic
sharpness criterion. The sharp part is not automatically the whole carrier:
already the scalar interval has only two sharp elements. For idempotent $p$,
if $b\le p$, then $p'\circ b\le p'\circ p=0$, so $b\circ p'=0$, and
$b=b\circ p=p\circ b$. This is an abstract compression identity on the
interval, but it does not specify the action on an arbitrary effect outside
$[0,p]$.

Higuchi's \cite{HiguchiMV} arXiv:2604.03324 distinguishes exactly which
weakened SEA axioms can persist on finite MV-effect algebras. For an atom $p$ with finite isotropic index $n\ge2$, write $q=(np)'$. The finite atom multiplicities give a divisibility obstruction: additivity and the
left unit constrain right multiples, while commuting-associativity and
complement interaction make the first non-Boolean scale fatal. Theorem~4.1
uses S1--S4, rather than requiring the full axiom set. Indeed
$p=n(p\circ p)\oplus(p\circ q)$ by the derived right unit.
Atomhood forces $p\circ p=0$ or $p$; the latter would imply
$np\le p$ and contradict cancellation. Since $p\mid p'$,
one obtains $p'\circ p=p$. Then
$p'=n(p'\circ p)\oplus(p'\circ q)$ forces $np\le p'$,
so $(n+1)p$ is defined, contrary to the isotropic index. Corollary~5.5 and
Theorem~6.1 give the stated weakened-product classifications (in the
particular finite MV settings). These are strictly different from
classification of all finite-dimensional convex products.

\section{Representative models and separating examples}
On a Boolean algebra, $a\circ b=a\wedge b$. On $[0,1]^X$ the product is
pointwise multiplication. On $\mathcal E(H)$ the standard product is
$A^{1/2}BA^{1/2}$. Its right-additivity follows from linearity and
monotonicity from positivity. Its zero-symmetry follows from
$A^{1/2}BA^{1/2}=0$ iff $B^{1/2}A^{1/2}=0$ iff
$B^{1/2}AB^{1/2}=0$. For positive operator inputs, commutation of the
standard sequential products is equivalent to ordinary operator
commutation (the nontrivial direction has independent operator-theoretic
proofs; see \cite{SEA-LW,SEA-Commute}). Ordinary commuting spectral calculus
then gives S4, and closure of commutants under linear and Jordan operations
gives S5.

These three examples establish that sharpness, commutativity and the cardinality
of carrier must be treated separately. Even a finite-dimensional quantum
model has an uncountable effect interval. On the qubit write
$P=\operatorname{diag}(1,0)$ and
$Q=\frac12\bigl(\begin{smallmatrix}1&1\\1&1\end{smallmatrix}\bigr)$.
Then $P\circ Q=P/2$ but $Q\circ P=Q/2$; $P\wedge Q=0$ in the
projection lattice. Thus the product is not the lattice meet. An example separating the associative laws takes $P,Q,I-P$: $(P\circ Q)\circ(I-P)=0$ whereas
$P\circ(Q\circ(I-P))=P/4$.
The example exposes why an associativity check must quantify all three
inputs rather than only special symmetric products.

\subsection{Failure of first-input additivity}
For orthogonal projections $P,Q$ and an effect $C$,
\[
(P+Q)\circ C-P\circ C-Q\circ C=PCQ+QCP.
\]
Since the two terms occupy opposite blocks, the difference vanishes iff
$PCQ=0$. This is Gudder's explicit sharp-input characterization
\cite[Lemma~5.2]{SEA-Gudder2020a}. Taking $P,Q$ complementary rank-one
projections and $C$ a coherent superposition shows that the product cannot
generally be additive in its first argument even on commuting first
inputs. A fortiori the convex homogeneity axiom does not mean bilinearity.
This elementary example also separates a sharp coarse-grained measurement
from the mixture of its fine-grained selective measurements.

\subsection{Order, root and domination counterexamples}
The SEA axioms do not force every effect algebra to extend to an SEA
\cite{SEA-GG}. Shen--Wu \cite{SEA-Root} show that roots need not be unique in
arbitrary SEAs, whereas the normal structure theorem below proves
uniqueness in the normal class. Their construction \cite{SEA-SharpDom}
shows that arbitrary SEAs need not be sharply dominating: existence of a
least sharp majorant is not a formal consequence of the SEA laws.
The average-value counterexample \cite{SEA-Average} and additional order
questions in \cite{SEA-Remarks} show why inequalities inferred from
scalar multiplication must be tested in the noncommuting setting. These
examples have a different logical role from the spectral phase family:
their failure mechanisms concern existence of order-theoretic structure,
not merely choosing a product on an already fixed operator interval.

\section{Subalgebras and embeddings}
A strong SEA embedding should be specified as injective, preserving and
reflecting defined sums, preserving complements and the constants, and
preserving the sequential product. Strongness of the additive embedding
implies order reflection, but injectivity of a map preserving defined sums
alone does not. The image of a SEA under a strong embedding is closed
under its internal sum, complement and product. If it also contains the
difference whenever two of its elements are comparable in the ambient
algebra, the induced order is the ambient restriction. These conventions
should not be confused with projecting onto an arbitrary order-unit
subspace: the latter need not be stable under sequential maps.

\begin{proposition}
Let $E=[0,u]$ in an ordered real vector space and suppose its product
has positive linear second-input maps. A unital ordered subspace $W$
inherits the restricted product on $[0,u]\cap W$ iff every such $L_a$
with $a\in[0,u]\cap W$ maps $W$ into $W$, provided this interval spans $W$.
If the underlying interval embedding reflects sums, the inherited SEA laws
follow.
\end{proposition}
\begin{proof}
If the interval is closed under the product, linearity and its spanning
property give invariance of $W$. Conversely, invariance gives closure under
the product and the order bounds give the correct interval. All axioms are
restricted from $E$; equality of products and definedness of sums are
reflected by the inclusion.
\end{proof}
This is an exact but nonalgorithmic closure condition, not a characterization
of arbitrary extendability. For a finite-dimensional order-unit convex
interval, the spanning hypothesis is automatic. Gudder's carrier subspace
results \cite{SEA-FiniteCEA} and the original interval theorem
\cite{SEA-GP} provide the additive geometry, not the required dynamical
invariance.

For example, the diagonal matrix effects form a classical sequential
subalgebra, whereas a generic affine plane of Hermitian matrices containing
the unit may fail closure under $\sqrt A B\sqrt A$. Real symmetric matrices
form a subalgebra for the standard product but need not be stable under
complex phase conjugation. This makes the product part of embedding data.
The passage from a corner to an embedded full algebra is also not automatic:
a corner $p\mathcal A p$ has unit $p$, not $1$. Treating it as unit-preserving
without a separate normalization changes the category. Compression
universal properties \cite{SEA-Universal} handle exactly the face and unit
data. In sequentially ordered SEAs the interval transport theorem
\cite[Thm.~5.8]{SEA-GG} compares $[0,b]$ with $[0,\widehat b]$ via division
by $b$ under explicit order and sharp-majorant assumptions; it is not a
general multiplication-based transport in arbitrary SEA.

\section{Morphisms, congruences and quotients}
A morphism of SEAs preserves constants, defined sums and the product.
A convex morphism preserves the scalar action; a normal morphism should
further preserve the relevant directed suprema. An isomorphism in the
product language is a bijection with a morphism inverse: an ordinary
effect algebra isomorphism may intertwine no chosen product. A homomorphism
$f$ satisfies $f L_a=L_{f(a)}f$ wherever the two products are defined.
Hence the kernel equivalence is stable under complement and product and
under comparable defined sums. For partial operations stability of a
kernel is weaker than saying that every pair of equivalence classes has
well-defined quotient-sum definedness.

To construct a quotient, the domain of its partial addition must be
specified in addition to the value. In particular, if $[a]\oplus[b]$ is
declared defined from one representative pair, check whether any other
representative pair with a defined sum has the same class result; this
alone need not prove the associativity-domain or complement axioms.
One safe construction is a surjective morphism onto a known SEA with
its image domain, assuming the quotient correspondence reflects the
chosen quotient sums. No general congruence lattice of universal-algebraic
type is asserted here. The effectus and total/partial computation
frameworks \cite{SEA-Effectus,SEA-Cho} provide categorical alternatives
in which partiality is explicit rather than conflated with a total
algebra quotient.

For the standard finite-dimensional complex factor, unit-preserving linear
order automorphisms are implemented by a unitary or antiunitary on the
underlying Hilbert space (equivalently unitary conjugation or conjugation
after transpose at matrix level). They preserve positive square roots
and the standard product; they need not preserve a nonstandard phase
assignment. Thus a carrier automorphism group can be larger than the
automorphism group of the SEA expansion. Related Jordan triple
endomorphism classifications \cite{SEA-Molnar} concern their own
continuity and domain assumptions. They must not be silently promoted to
classification of all SEA endomorphisms.

\section{Generation, free objects, and presentations}
The closure of a generating set under $'$ and $\circ$ and all internally
defined partial sums is a natural generated partial algebra. In a concrete
SEA one can form it by iterating finitary operations; the distinction
between ambient sum-domain and internally reflected differences must be
recorded. With scalar homogeneity in the signature this iteration is not
countable in general, even from a single generator. For example $1$
generates all real scalar effects when every $\lambda\in[0,1]$ is named.
For the bare algebraic signature a finitely generated substructure has
at most countably many term values whenever the closure operation is
finitary; cardinality alone says nothing about freeness.

In presenting an SEA by generators and relations, one must retain
affirmative assertions of definedness as well as equations, for example
$a\oplus b\downarrow$ versus $a\oplus b=c$. Consider two proposed
presentations with relations $a\circ b=0$ and $a\mid b'$ versus only
$a\circ b=0$. S3 and S4 derive the former from the latter. A relation
stating $a\oplus b=c$ is more than a formal equation: it enforces
orthogonality and determines the difference $c\ominus a$. Missing
domain requirements can generate spurious models in a totalized syntax.

The categorical constructions for bare EAs and effectuses
\cite{SEA-VDW,SEA-EffectusDichotomy,SEA-Lachman} emphasize the distinction
between a free presentation of the additive layer and the existence of
an SEA expansion. A universal group or tensor product of underlying EAs
does not provide the total product automatically. The open question of
a usable free SEA presentation with guarded sums is not answered by a
finite-dimensional Hilbert representation. Decidability of a fixed
matrix fragment below should therefore be interpreted as fragment
decidability, not a word-problem solution for free SEAs.

\section{Products, central sums and pastings}
Coordinatewise products of SEAs form SEAs, and their unit and order are
coordinatewise. The uniqueness theorem of Gudder--Greechie \cite[Thm.~4.6]{SEA-GG}
is stronger: the ordinary direct product effect algebra has a unique
sequential product exactly if each factor does. The mechanism is central
coordinate idempotents that commute with all elements and constrain
each left action. For finite products, if $e_i$ is the central factor
unit, then multiplication by $e_i$ isolates the $i$th coordinate.
Consequently the coordinate formulas cannot be mixed by an alternative
product satisfying the axioms. This is not a theorem about arbitrary
coproducts or shared subalgebra gluings.

A horizontal sum of partial event structures identifies only zero and
unit. It leaves cross-block sequential multiplication unspecified. For
example two nontrivial four-element Boolean branches yield the six-element
$MO_2$ additive structure. Since a finite-carrier SEA is Boolean, the
resulting horizontal sum cannot carry any SEA product, despite the
two local Boolean products agreeing perfectly on their overlap.
This example is a definitive obstruction to unrestricted
pasting of SEA products, not to arbitrary ordered-interval extensions
in larger models.

A more appropriate reconstruction problem uses an ambient positive cone
and local left maps. The maps must extend positively on the entire
ambient interval and satisfy global compatibility (S3--S5), including
for pairs in different branches. One may exploit a fixed common sharp
compression and prescribed cone embeddings, but the operation still
needs to exist on all pairs. The later composition chapter discusses
tensor products, which impose a different cross-factor compatibility.

\section{Centers, commuting substructures and factorization}
The sequential commutant of a set $S$ is $S^\mid=\{a:a\mid s\text{ for all }s\in S\}$.
S4--S5 show that it is closed under complement, sequential product,
and defined sums, contains the unit, and is closed under comparable
differences: if $x\le y$ are members, $y\ominus x=(x\oplus y')'$ is
also a member. A general single commutant need not be commutative.
In the bicommutant of a single element, the commutation is stronger:
since $a\in\{a\}^\mid$, any bicommutant element belongs to $\{a\}^\mid$
and commutes with every other bicommutant element. Consequently the
bicommutant forms a commutative effect monoid with associative
multiplication by S4. It is a natural place to search for powers and roots.

If $p$ is a sharp element commuting with every $a$, then $p'\mid a$
as well and
\[
a=a\circ p\oplus a\circ p'=(p\circ a)\oplus(p'\circ a).
\]
The two terms lie in $[0,p]$ and $[0,p']$. Each factor has the induced
unit and product; any pair $(b,c)$ in these intervals has $b\oplus c$
defined because $b\le p$ and $c\le p'$. Additivity and the identities
on the intervals recover $p\circ(b\oplus c)=b$ and
$p'\circ(b\oplus c)=c$. S4 and commutation give product factorization,
e.g. $p\circ(a\circ b)=(p\circ a)\circ b=(p\circ a)\circ(p\circ b)$
by associativity with $p$; the last equality uses
$(p\circ a)\circ p=p\circ a$. Thus a central sharp gives a genuine
direct factorization, not a generic distributivity identity.
The converse follows from coordinate units. The normal structure theorem
uses such central Boolean decompositions rather than arbitrary
commuting sharp elements.

For a commutative directed-complete effect monoid, Westerbaan--Westerbaan--van
de Wetering classify its Boolean and continuous-function components
\cite{SEA-MonoidStructure}; the related normal SEA theorem
\cite{SEA-Normal} applies this geometry inside commutative bicommutants.
A convex scalar action is not universally meaningful for a Boolean
factor; a purely almost-convex normal component is not simply a convex
operator interval. These distinctions are essential to understanding
the center as a source of decomposition rather than a covert linearization.

\section{Representations and rigidity hypotheses}
An order-unit representation of a convex EA is not yet a representation of
a sequential product. The convex interval theorem of Gudder--Pulmannov\'a
\cite{SEA-GP} represents the carrier by an interval in an ordered real
vector space with order unit. For each fixed left input, positivity and
homogeneity imply that the left map extends uniquely to a positive linear
map on the real span. If $0\le a\le1$ its operator norm is $\|a\|$ in the
order-unit norm: $L_a(1)=a$, and positivity implies
$-\|b\|a\le L_a(b)\le\|b\|a$. This argument gives continuity in the
second variable, not continuity in $a$.

\subsection{Comparability and spectrality}
The spectral representation methods of Gudder
\cite{SEA-GudderCEA,SEA-Contexts} compare contexts of one-dimensional
sharp effects and their transition probabilities. Strong comparability
and inverse-preservation enter the relevant finite-dimensional
characterization of convex ordered sequential structures. In particular
the contexts alone do not determine a Hilbert realization.
Jen\v{c}ov\'a--Pulmannov\'a \cite[Thm.~5.14]{SEA-Spectral} repair the
scope of spectrality implications. A strongly Archimedean convex SEA
with property A and monotone $\sigma$-complete maximal commuting
subalgebras is spectral; the converse has an additional norm-completeness
requirement. Their Theorem~5.16 treats a simple-element assumption
separately. A proof must use a maximal annihilator to obtain projection
covers and compare the relevant spectral resolutions. Mere existence
of ordered linear coordinates is insufficient.

The contrast between spectral resolutions \cite{SEA-SpectralResolution},
geometric versus algebraic spectrality \cite{SEA-Geometry}, and
spectral order-unit spaces \cite{SEA-SpectralOUS} is substantive:
a spectral resolution is a family of compatible sharp cuts, the
compression base supplies positive retractions associated with projections,
and smooth geometry may determine transition probabilities and Jordan
structure. The presence of one does not imply the rest absent the stated
comparability and completeness hypotheses. In particular the canonical
spectral order can be a lattice order even when the operator order is not;
one must not use spectral lattice meets in an EA calculation about the
usual positive order.

Lei--Su--Wu \cite[Thm.~2.3]{SEA-Continuity} prove joint norm continuity
of the standard Hilbert product by continuity of functional calculus.
Their Thms.~3.3, 3.6, 3.8 and 3.11 analyze continuity with fixed left
input and varying second argument in weak operator, order and
interval topologies. They give separate failures in the first
argument. This result must not be transferred to arbitrary SEAs or
nonstandard spectral phase operations without further hypotheses.

\subsection{Uniqueness and reconstruction}
Gudder--Latr\'emoli\`ere \cite[Thm.~3.3]{SEA-GL}
axiomatize the standard Hilbert product by trace duality, unit, the square
iteration law, first-argument strong-operator continuity and pure-state
preservation. Their proof uses the dual trace pairing and purity of
the map; these assumptions are substantially stronger than S1--S5.
Westerbaan--Westerbaan \cite[Thm.~4]{SEA-Universal} characterize the
standard product in von Neumann algebras using universal corner and
compression properties, with separate iteration, functorial and symmetry
axioms. The proof compares the universal factorization through the support
corner with the corresponding standard compression and constrains the
unitary ambiguity. This is a different uniqueness mechanism.

Van de Wetering \cite[Thms.~5.9,5.14,5.19]{SEA-Three} gives
invariance and norm-continuity, symmetry of an inner product, and
comparison between invertibility-preserving products as alternative
rigidity hypotheses. The finite-dimensional sequential product space
theorems \cite[Thms.~1,2]{SEA-Jordan} reconstruct a Euclidean Jordan
algebra from a homogeneous self-dual ordered cone with the spectral and
continuity assumptions specified there. Their Theorem~3 adds a locally
tomographic self-composite that respects the sequential structure and
forces complex matrix algebraic form. Theorem~4 has a separate
$\sigma$-sequential framework with comprehensive and quadratic conditions.
These results do not imply that every finite-dimensional convex SEA has
a Euclidean Jordan carrier.

\begin{center}
\begin{tabular}{p{.28\linewidth}p{.31\linewidth}p{.31\linewidth}}\hline
Input & Conclusion & Missing in bare SEA\\\hline
Convex addition & Ordered interval & Specified left dynamics\\
Analytic sequential product space & Homogeneous self-dual cone, EJA & Spectral/continuity assumptions\\
Universal corners and compressions & Standard product in von Neumann settings & Functorial and symmetry conditions\\
Invariant continuous product & Rigidity in designated operator settings & Covariance and regularity\\
JB effect interval & Standard quadratic product exists & Uniqueness of all SEA products\\\hline
\end{tabular}
\end{center}

\section{Equational and quasi-equational questions}
The signature of bare SEAs includes both a total binary operation and a
partial one. A universal guarded implication such as
\[
a\circ b=b\circ a\Longrightarrow
a\circ(b\circ c)=(a\circ b)\circ c
\]
is not an unconditional equation. For term comparison in a fixed carrier
one can define the definedness predicate inductively and then specify
whether a claim is about both sides being defined and equal, about
conditional equality on common domains, or about equivalence of
domains. These are distinct theories. A decision procedure for one
may not extend to another.

On a fixed convex real interval one can study terms with named scalar
multiplications; arbitrary real constants do not have finite effective
encodings. For decidability questions one must fix rational coefficients
or a specified computable coefficient domain. On a complex matrix
interval of bounded finite dimension with the \emph{standard} product,
terms can be translated to real polynomial equations and inequalities
by replacing every square root by a new positive semidefinite variable
$X$ with $X^2=A$. Positivity of $X$ makes the square root unique.
A term $a\oplus b$ is defined precisely when $I-a-b$ is positive;
matrix positivity can be encoded by all principal minors or by a
positive square factorization. Hermitian complex matrices are represented
by their real and imaginary parts. Any fixed-size universal equality
or guarded implication then has a first-order real-closed-field expression.
Quantifier elimination decides that expression; the method gives no
dimension-uniform proof because variable count and matrix size depend on
$d$. For nonstandard logarithmic phase products the spectral functions
need not be semialgebraic, so even the fixed-dimensional procedure has to
be restricted to the standard product or another explicitly semialgebraic
ansatz.

For word observations, the scalar finite-length distinction has a sharper
linear-algebraic argument, given in the complexity chapter. It serves as
a warning against an attempted undecidability reduction that encodes
only fixed finite-dimensional linear output.

\section{Classification: finite carriers, finite-dimensional models, and phases}
A finite carrier and a finite-dimensional carrier cannot be conflated.
Gudder--Greechie \cite{SEA-GG} give examples of non-Boolean finite EAs
that cannot be sequentially expanded. The normal structure theorem
\cite[Cor.~60]{SEA-Normal} proves every finite SEA is Boolean. In fact
finite directed subsets attain greatest elements, so normality
conditions involving their suprema are automatic. The alternatives
to the Boolean component contain nontrivial continuous scalar
families. They cannot occur in a finite carrier.
In contrast, an $n$-by-$n$ matrix effect algebra contains
uncountably many effects and a large family of possible sequential
products. Its concrete EJA structure permits a precise classification
under a prescribed sharp compression.

\subsection{Spectral-function models and identifiability}

Shen and Wu \cite[Sec.~3, Thm.~3.1]{SEA-SW} give an exact criterion for spectral-function products
\[
A\diamond B=f_A(A)Bf_A(A)^*,
\qquad |f_A(t)|=\sqrt{t}\quad(t\in\sigma(A)).
\]
They prove that the SEA law is equivalent, within this family, to these amplitude conditions together with (as in their sequential product condition) $f_A(A)f_B(B)\simeq f_{AB}(AB)$ for $AB=BA$, where $\simeq$ denotes equality up to a scalar of modulus one. This is a construction/classification within an ansatz, not a classification of all arbitrary SEA operations.

A standard nontrivial example, cited by Shen--Wu from Liu--Wu, is
\[
f_A(t)=\begin{cases}t^{1/2+i s},&t>0,\\0,&t=0,\end{cases}\qquad s\in\mathbb R .
\]
Commuting spectral calculus verifies the phase-composition condition. Every projection $P$ is mapped to $f_P(P)=P$; hence every such product has $P\diamond B=PBP$. They also all agree on scalar effects. However, with $A=\operatorname{diag}(1,\lambda)$, $0<\lambda<1$, and $B=\frac12\left(\begin{smallmatrix}1&1\\1&1\end{smallmatrix}\right)$ the off-diagonal entry has factor $\lambda^{1/2-is}$. If $s\log\lambda\notin 2\pi\mathbb Z$, it differs from the standard product. Thus sharp-filter uniqueness is false. No new proof of this known counterexample is claimed.
A natural stronger hypothesis prescribes finitely many unsharp probes. Here too one must distinguish a one-parameter family from the full spectral-function family.
\begin{proposition}
For the global logarithmic phase family $f_A(t)=t^{1/2+i s}$, prescribing the standard full left map for two effects $A_j=\operatorname{diag}(1,\lambda_j)$, $0<\lambda_j<1$, with ratio $\log\lambda_1/\log\lambda_2$ irrational, forces $s=0$.
\end{proposition}
\begin{proof}
Equality of the left maps on a matrix effect with a nonzero off-diagonal entry forces $s\log\lambda_j\in2\pi\mathbb Z$ for both $j$. If $s\ne0$, both integers are nonzero and their ratio is the given irrational real, impossible.
\end{proof}
This proof is elementary and closes only the one-parameter family. It motivates checking the broader class before treating finite anchor rigidity as an open problem.

\begin{proposition}
For any finite set $\mathcal F$ of effects on $\mathbb C^2$, there exists a nonstandard first-coordinate norm-continuous sequential product in the Shen--Wu spectral family agreeing with the standard full left map for each $A\in\mathcal F$ and every projection.
\end{proposition}
\begin{proof}
A nonscalar qubit effect has a unique maximal abelian matrix *-subalgebra, determined by its unoriented Bloch axis, parametrized by the real projective plane. Choose a continuous real function $h$ on this compact axis space vanishing on the finitely many axes determined by the nonscalar effects of $\mathcal F$ but not identically zero (for example distance from the finite set, or a nonzero constant when the set is empty). For each nonscalar $A$, write $s_A=h(\ell_A)$ and define $f_A(t)=t^{1/2+i s_A}$ for $t>0$, zero at zero; for scalar effects use the standard function $f_A(t)=\sqrt t$. Every amplitude is $\sqrt t$. Commuting nonscalar $A,B$ share the axis; if $AB$ remains nonscalar, phase multiplicativity holds exactly. If the product is scalar, the phase discrepancy is a scalar of modulus one on its support. If one argument is scalar and the product nonscalar, the phase difference from multiplicativity is again a scalar. The zero-product case is immediate. Hence the Shen--Wu criterion applies. The resulting left map is unchanged on all $A\in\mathcal F$ and projections.

On nonscalar effects, the axis varies continuously locally, and boundedness of $h$ gives continuity of the scalar functions $t^{1/2+i h(\ell)}$ even at $t=0$ by the uniform $\sqrt t$ bound. At a nonzero scalar effect $\lambda I$, both eigenvalues tend to $\lambda$ and the two phases have ratio tending uniformly to one since $h$ is bounded; their common limiting phase may vary but cancels from the map $B\mapsto f_A(A)Bf_A(A)^*$. At the zero effect the norm of the left map is at most $\|A\|$. Thus left-map norm continuity holds everywhere. On an axis where $h\ne0$, pick $0<\lambda<1$ with $h\log\lambda\notin2\pi\mathbb Z$ and use the off-diagonal test proved above to obtain a nonstandard value.
\end{proof}
This illustration uses known spectral products and refutes finite-anchor uniqueness even with norm continuity. A meaningful remaining problem uses an orbit schema rather than a finite list of points. The following additional reduction settles a particular two-orbit test within the entire continuous spectral-function family, not only the global one-parameter subfamily.
\begin{proposition}
Let a norm-continuous sequential product on a finite-dimensional complex matrix effect interval belong to the Shen--Wu family. Fix positive $\alpha,\beta$ with irrational ratio. If its full left maps agree with the standard ones on every $I-P+e^{-\alpha}P$ and $I-P+e^{-\beta}P$ with $P$ a rank-one projection, then it is standard.
\end{proposition}
\begin{proof}
For fixed $P$ define $A_t=I-P+e^{-t}P$ for $t\ge0$. Write $f_{A_t}(A_t)=v_t A_t^{1/2}$, with $v_t$ unitary. The induced automorphism $\Theta_t(B)=v_tBv_t^*$ is determined independent of scalar phase and continuous because the left maps are continuous and $A_t$ is invertible. The multiplicativity criterion for $A_tA_s=A_{t+s}$ gives $\Theta_t\Theta_s=\Theta_{t+s}$. Extend the continuous semigroup to $\mathbb R$ by inverses. Equality with the standard maps at $\alpha,\beta$ says $\Theta_\alpha=\Theta_\beta=\mathrm{id}$. The subgroup $\mathbb Z\alpha+\mathbb Z\beta$ is dense in $\mathbb R$, so $\Theta_t$ is the identity for every $t$. Every positive invertible matrix effect is a commuting product of these attenuations along the rank-one spectral projections of an orthonormal eigenbasis, and the same multiplicativity criterion gives trivial phase automorphism for the product. Finally, continuity extends standardness from invertible effects to all effects.
\end{proof}
This proposition is an elementary deduction from the known phase criterion; no novelty is claimed. In fact, the same finite-dimensional test holds among all norm-continuous sequential products on the matrix effect interval: van de Wetering \cite[Lemma~5.8]{SEA-Three} supplies a unitary in the double commutant implementing the relative order automorphism of each simple invertible effect, and Proposition 5.7 supplies multiplicativity for commuting simple invertibles. Every finite-dimensional invertible effect is simple. Therefore the preceding argument applies by replacing the phase formula with these relative automorphisms. The extension by continuity is identical. This is a direct consequence of those published lemmas, not a new general characterization. The next classification answers affirmatively the question whether standardness on all invertible effects determines the noninvertible left maps without first-coordinate continuity. The remaining question concerns restricted tests on the invertible interior. A one-orbit test alone cannot suffice, since the global logarithmic phase with $s\alpha\in2\pi\mathbb Z$ is then standard on that orbit.
\subsection{Finite-EJA classification with prescribed sharp compressions}
The unpublished, independently checked FRT013 report \cite{FRT013} asks to fix a convex SEA's sharp effects and their left actions, and to classify all differing sequential operations on the same Jordan ordered unit structure by exact phase (unitary or automorphism) cocycles on the invertible effects. It requires checking the SEA laws rather than restricting a priori to standard Hilbert compression or an already postulated spectral ansatz. General convex SEA extension is an independent obligation in the original registry. The report resolves the finite-dimensional Jordan case completely, including exceptional factors, without replacing the unrestricted question by that case.

Write \(J\) for a unital JB-algebra, with Jordan product \(x\op y\), unit \(1\), positive cone \(J_+\), effect interval \(E=[0,1]\), and operators
\[
 T_x y=x\op y,\qquad Q_x=2T_x^2-T_{x^2}.
\]
These are not sequential left maps. We write \(x\mid_J y\) for \(T_xT_y=T_yT_x\). The standard sequential product is \(a\circ_0 b=Q_{\sqrt a}b\). The quadratic maps are positive, with \(Q_x(1)=x^2\), and \(Q_x^{-1}=Q_{x^{-1}}\) for invertible \(x\); the fundamental identity is \(Q_{Q_x y}=Q_xQ_yQ_x\). In JB(W)-algebras, operator commutation is equivalent to generation of an associative subalgebra of mutually operator-commuting elements; see \cite[Theorems 3.12--3.13]{SEA-Commute}. In particular \(Q_{\sqrt a}b=a\op b\) for commuting effects. The operator commutant \(\{a\}'_J\) is a norm-closed Jordan subalgebra: powers of each element commuting with \(a\) commute with \(a\), so polarization of \((x+y)^2\) gives closure under products. In JBW-algebras it is weak-star closed, using separate weak-star continuity of the Jordan product. For invertible \(a,b\) that operator-commute, \(Q_{\sqrt a}Q_{\sqrt b}=Q_{\sqrt{a\op b}}\), by commutation and the fundamental identity (the same formula holds for singular commuting positives).

Use precisely the convex SEA axioms: additivity in the second argument for defined sums, \(1\circ a=a\), \(a\circ b=0\Rightarrow b\circ a=0\), and, writing \(a\mid_\circ b\) for equality of the two orders,
\[
\begin{split}
 a\mid_\circ b&\ \Rightarrow\
 a\mid_\circ(1-b),\quad a\circ(b\circ c)=(a\circ b)\circ c;\\
 c\mid_\circ a,\ c\mid_\circ b&\ \Rightarrow\
 c\mid_\circ(a\circ b),\quad c\mid_\circ(a+b)\text{ if }a+b\le1.
\end{split}
\tag{1.1}
\]
Convex homogeneity in both arguments for scalars in \([0,1]\) is included. These imply \(a\circ1=a\), \(0\le a\circ b\le a\), and monotonicity in the second argument. We prescribe the sharp left action
\[
 p\circ b=Q_pb \quad(p^2=p).
 \tag{1.2}
\]
The ordered effect structure fixes the sharp effects as the projections. We will not assume that the unspecified products are normal or norm-continuous in the first coordinate. Van de Wetering \cite[Propositions 5.3--5.7 and Lemma 5.8]{SEA-Three} has important necessary-direction results for simple invertible effects, including relative automorphisms and commuting multiplicativity. Shen--Wu \cite[Section 3, Theorem 3.1]{SEA-SW} treats the finite complex matrix spectral-function ansatz. The report gives a converse for arbitrary finite EJAs and explicitly solve the independent cocycle constraints, not merely construct one-parameter examples.

\subsection{Necessary conditions from the SEA axioms}
By additivity and convex homogeneity, \(b\mapsto a\circ b\) has a unique positive real-linear extension \(L_a:J\to J\) with \(L_a(1)=a\); positivity and the order unit give \(\|L_a\|\le\|a\|\). Extend \(a\mapsto L_a\) to all \(a\ge0\) by positive rescaling; the scalar homogeneity makes this well-defined. Associativity for commuting effects extends by the same rescaling. The parenthesized equation labels (1.1)--(5.3) in this proof retain the FRT013 numbering for comparison. We work first in any JBW-algebra (thus including all finite EJAs). Its spectral projections are available in \(J\).

\begin{lemma}[Operator commutation implies sequential commutation]\label{lem:c}
Under (1.2), for every convex SEA on a JBW effect interval the following implication holds, and in finite dimension its converse holds as well:
\[
 a\mid_J b\quad\Longrightarrow\quad a\mid_\circ b;
 \qquad a\mid_J b\ \Rightarrow\ L_a(b)=a\op b.
 \tag{2.1}
\]
\end{lemma}
\begin{proof}
For a projection \(p\), if \(0\le b\le p\) then \(Q_p b=b\); also \(Q_{1-p}b=0\) by Peirce positivity, so the zero axiom gives \(b\circ(1-p)=0\). Additivity gives \(b\circ p=b\). If \(b\le1-p\), the corresponding commute with \(1-p\) gives commute with \(p\) by (1.1). If \(p\mid_J b\), the Peirce \(1/2\) component of \(b\) relative to \(p\) vanishes; decompose \(b=Q_pb+Q_{1-p}b\), a sum of the two types just considered. The common-commuter sum axiom yields \(p\mid_\circ b\). Conversely if \(p\mid_\circ b\), then \(1-p\mid_\circ b\), and
\(b=b\circ p+b\circ(1-p)=Q_pb+Q_{1-p}b\). This means the Peirce \(1/2\) component vanishes, equivalent to \(p\mid_J b\).

Suppose \(a\mid_J b\). Every spectral projection of \(b\) operator-commutes with \(a\): use the associative JBW subalgebra generated by \(a,b,1\) and \cite[Thm.~3.12]{SEA-Commute}. For each such projection \(p\), \(L_a(p)=Q_p a=a\op p\). Approximate \(b\) in norm by finite linear combinations of its spectral projections. Continuity of the \emph{linear right-input map} \(L_a\) (not first-input continuity) implies \(L_a(b)=a\op b\) and similarly \(L_b(a)=a\op b\).

For the converse in the finite-dimensional setting, the SEA commutant of a fixed element is closed under scalar multiples, complements, defined sums, and differences of comparable members (use complements and sums). Consequently it contains every effect that is a real linear combination of its finitely many members: write it as a difference of positive linear combinations, scale both sums to effects using a common scalar, apply the difference property, and rescale by the reciprocal (using homogeneity, which also reflects commute under positive nonzero scaling on effects). If \(a\mid_\circ b\), the common-commuter product axiom puts every sequential power of \(a\) in the commutant of \(b\); those powers are Jordan powers by the already proved forward direction. Spectral projections of \(a\) in finite dimension are polynomials in \(a\), hence commute with \(b\) sequentially, and consequently in Jordan sense. Their linear combination \(a\) then operator-commutes with \(b\).

For arbitrary JBW-algebras the remaining implication is established below after the spectral-cutoff reconstruction proves normality of the left maps. The forward implication and all sharp-projection assertions above do not depend on that reconstruction.
\end{proof}

\begin{lemma}[Invertible phase maps]\label{lem:inv}
On any JBW-algebra, for every positive invertible \(a\) the extended \(L_a\) is a positive order isomorphism, and
\[
 L_a=Q_{\sqrt a}\alpha_a,\qquad
 \alpha_a\in\Aut(J),\quad
 \alpha_a(b)=b\text{ for all }b\in\{a\}'_J .
 \tag{2.2}
\]
Furthermore
\[
 \alpha_1=\mathrm{id},\quad
 \alpha_{\lambda a}=\alpha_a\ (\lambda>0),\quad
 \alpha_{a\op b}=\alpha_a\alpha_b
 \quad\text{for }a,b>0\text{ invertible with }a\mid_J b .
 \tag{2.3}
\]
Here and subsequently \(a>0\) invertible means bounded below by a positive scalar unit.
\end{lemma}
\begin{proof}
The forward half of Lemma~\ref{lem:c} ensures that \(a,a^{-1}\) multiply ordinarily in the SEA sense (after permitted rescaling). They commute sequentially, so associativity in (1.1) gives \(L_{a^{-1}}L_a=L_a L_{a^{-1}}=L_1=\mathrm{id}\). Both maps are positive. Since \(Q_{a^{-1/2}}\) and its inverse are positive as well, \(\alpha_a=Q_{a^{-1/2}}L_a\) is a unital linear order isomorphism, hence a Jordan automorphism by the order characterization for unital JB-algebras (see \cite{HO}). If \(b\) operator-commutes with \(a\), its effects have \(L_a(b)=a\op b=Q_{\sqrt a}b\); the commutant is spanned by its effects, so \(\alpha_a\) fixes it pointwise. In particular \(\alpha_a(a)=a\). Homogeneity gives the scaling identity and \(\alpha_1=\mathrm{id}\). For \(a,b\) commuting, \(\alpha_a\) fixes \(b,\sqrt b\); any Jordan automorphism satisfies \(\alpha Q_x=Q_{\alpha(x)}\alpha\). Hence
\[
 L_{a\op b}=L_aL_b=Q_{\sqrt a}Q_{\sqrt b}\alpha_a\alpha_b
 =Q_{\sqrt{a\op b}}\alpha_a\alpha_b.
\]
Cancel the invertible quadratic map. Swapping \(a,b\) gives commuting phase maps for this pair.
\end{proof}

\subsection{Reconstruction on singular effects: the finite case}
We first settle the entire classification in finite dimensions and subsequently give the extra JBW cutoff arguments. For a given collection of maps (2.2)--(2.3) indexed by the positive invertible cone, define a left map for every effect \(a\): write \(p=s(a)\) for its support idempotent (sum of the positive-eigenvalue spectral idempotents), and set
\[
 \widehat a=a+(1-p),\qquad
 L^{\alpha}_a=Q_{\sqrt a}\alpha_{\widehat a}.
 \tag{3.1}
\]
This includes \(p=0\) or \(1\), so \(L^\alpha_0=0\) and the previously given formula holds when \(a\) is invertible. Formula (3.1) is forced for every genuine SEA, since \(p\mid_J\widehat a\), \(a=p\op\widehat a\), and therefore
\(L_a=L_pL_{\widehat a}=Q_p Q_{\sqrt{\widehat a}}\alpha_{\widehat a}\).
The commuting quadratic identity gives (3.1). In this calculation, \(Q_p Q_{\sqrt{\widehat a}}=Q_{\sqrt a}\) on all of \(J\), not only within the support corner.

\begin{lemma}[Exact corner consistency]\label{lem:corner}
Let \(q\) be an idempotent operator-commuting with \(a\), such that \(q\le s(a)\). If \(h>0\) is invertible, operator-commutes with \(a,q\), and \(Q_q h=Q_q a\), then
\[
 Q_q L^\alpha_a=Q_q Q_{\sqrt h}\alpha_h.
 \tag{3.2}
\]
All maps \(L^\alpha_a\) commute with \(Q_q\) whenever \(q\mid_J a\).
\end{lemma}
\begin{proof}
The invertible ratio \(d=h\op\widehat a^{-1}\) operator-commutes with \(\widehat a,q\) and equals \(q\) in the \(q\)-corner. In a Peirce decomposition with respect to \(q\), both \(h\) and \(\widehat a\) have only Peirce \(1\) and \(0\) parts. Thus \(d\) operator-commutes with every element of the Peirce 1 subalgebra \(Q_qJ\), since it is the corner unit on that subalgebra and has only a corner-orthogonal remaining part. The phase \(\alpha_d\) fixes \(q\) and that whole subalgebra pointwise. By (2.3), \(\alpha_h=\alpha_{\widehat a}\alpha_d\); \(\alpha_{\widehat a}\) fixes \(q\), so \(Q_q\alpha_h=Q_q\alpha_{\widehat a}\). The quadratic maps commute with \(Q_q\) and their compressed values are \(Q_{q\op\sqrt a}=Q_{q\op\sqrt h}\). This proves (3.2). If \(q\mid_J a\), then \(q\mid_J\widehat a\) as well, and \(\alpha_{\widehat a}\) fixes \(q\), so both factors in (3.1) commute with \(Q_q\).
\end{proof}

\begin{theorem}[Cocycle classification on every finite EJA]\label{thm:eja}
Let \(J\) be any finite-dimensional Euclidean Jordan algebra. Equations (2.2)--(2.3), interpreted as conditions on Jordan automorphism data, are necessary and sufficient for (3.1) to define a convex SEA product \(a\circ b=L^\alpha_a(b)\) with (1.2). The correspondence is bijective. In particular it is independent of any assumed first-coordinate continuity.
\end{theorem}
\begin{proof}
Necessity and uniqueness were established above. For sufficiency hew to all the axioms explicitly.

Every \(L^\alpha_a\) is positive and linear, sends \(1\) to \(a\), and sends \([0,1]\) into \([0,a]\). It gives defined-sum additivity and homogeneity in the second argument. For \(a=1\) it is the identity; for a sharp \(p\), \(\widehat p=1\) and \(L^\alpha_p=Q_p\).

For \(\lambda>0\) and \(p=s(a)\), \(\widehat{\lambda a}=\widehat a\op(\lambda p+1-p)\). The latter factor's phase fixes \(Q_pJ\) pointwise, as in Lemma~\ref{lem:corner}. Both factors fix \(p\). Thus their induced phases agree on compression to \(p\), and \(Q_{\sqrt{\lambda a}}=\lambda Q_{\sqrt a}\) gives \(L^\alpha_{\lambda a}=\lambda L^\alpha_a\); the zero scalar case is immediate. This yields convex homogeneity in both arguments.

When \(a\mid_J b\), its invertible support extension \(\widehat a\) operator-commutes with \(b\), so \(\alpha_{\widehat a}(b)=b\) and \(L^\alpha_a(b)=a\op b\). For the converse assume \(L^\alpha_a(b)=L^\alpha_b(a)\). Use the canonical associative trace inner product \(\langle x,y\rangle=\tr(x\op y)\), preserved by every Jordan automorphism. Quadratic operators for positive elements are positive semidefinite selfadjoint operators for this inner product (their Peirce eigenvalues are nonnegative). Since \(\alpha_{\widehat a}\) fixes \(a\), selfadjointness gives
\[
 \langle a^2,b\rangle=\langle a,L^\alpha_a(b)\rangle
 =\langle a,L^\alpha_b(a)\rangle.
\]
In the right side, \(\beta=\alpha_{\widehat b}\) commutes with \(Q_{\sqrt b}\), since it fixes \(b\) and \(\sqrt b\); it is orthogonal for the trace inner product. Hence the Cauchy--Schwarz inequality for the vectors \(Q_{\sqrt b}^{1/2}a\) and \(\beta Q_{\sqrt b}^{1/2}a\) gives
\[
 \langle a,L^\alpha_b(a)\rangle
 \le \langle a,Q_{\sqrt b}a\rangle
 \le \langle a,T_b a\rangle=\langle a^2,b\rangle. \tag{3.3}
\]
For the second inequality choose a Jordan frame diagonalizing \(b=\sum_i\mu_i e_i\), and write the orthogonal Peirce decomposition \(a=\sum_i a_{ii}+\sum_{i<j}a_{ij}\). On \(J_{ii}\) both \(T_b,Q_{\sqrt b}\) have eigenvalue \(\mu_i\), and on \(J_{ij}\) their eigenvalues are \((\mu_i+\mu_j)/2,\sqrt{\mu_i\mu_j}\). Therefore the difference is exactly
\[
 \langle a,(T_b-Q_{\sqrt b})a\rangle
   =\tfrac12\sum_{i<j}(\sqrt{\mu_i}-\sqrt{\mu_j})^2\|a_{ij}\|_2^2.
\]
The inequalities in (3.3) are all equalities, so \(a_{ij}=0\) whenever the eigenvalues differ. Thus \(a\) has only block-diagonal components relative to the spectral idempotents of \(b\), giving \(a\mid_J b\). Consequently the sequential commute premise is \emph{exactly} Jordan operator commutation. This proves the missing non-spurious implication without assuming it as an additional axiom.

The zero axiom follows separately: if \(L^\alpha_a(b)=0\), then \(Q_{\sqrt a}\alpha_{\widehat a}(b)=0\); since \(\alpha_{\widehat a}\) fixes \(\sqrt a\), this is equivalent to \(Q_{\sqrt a}b=0\). The standard JB zero lemma and operator-commutation criterion \cite[Lemma 4.1, Theorem 4.2]{SEA-Commute} give \(a\mid_J b,\ a\op b=0\). Hence \(L^\alpha_b(a)=0\).

Complement commutation and the common-commuter sum axiom follow from linear operator commutation. For the common-commuter product axiom, if \(c\mid_J a,b\), then \(c\mid_J\widehat a\), so \(\alpha_{\widehat a}\) fixes \(c\) and preserves its operator commutant. Since this commutant is a Jordan subalgebra and \(\sqrt a\) belongs to it, \(Q_{\sqrt a}\alpha_{\widehat a}(b)\) belongs to it. This gives exactly the required sequential commutation.

It remains to show associativity on commuting pairs, including singular ones. For \(a\mid_J b\), put \(c=a\op b\) and \(q=s(c)=s(a)\op s(b)\), the product of commuting support projections. By positivity, for any effect \(z\) both \(L^\alpha_a L^\alpha_b(z)\) and \(L^\alpha_c(z)\) lie in \([0,c]\subseteq[0,q]\); a positive element bounded by \(q\) is fixed by \(Q_q\). If \(q=0\) both maps vanish. Otherwise let
\(a'=Q_q a+1-q,\ b'=Q_q b+1-q,\ c'=Q_q c+1-q\).
These are positive invertible, mutually operator-commuting and \(a'\op b'=c'\), by finite spectrality on the \(q\)-corner. They are admissible extensions in Lemma~\ref{lem:corner}. Write \(L'_d=Q_{\sqrt d}\alpha_d\) for invertible \(d\). Using (3.2), commutation with \(Q_q\), and the invertible cocycle,
\[
 Q_qL^\alpha_aL^\alpha_b
 =Q_q L'_{a'} Q_qL^\alpha_b
 =Q_qL'_{a'}L'_{b'}=Q_qL'_{c'}=Q_qL^\alpha_c.
\]
Removal of the corner compression by the preceding support observation proves the full equality on effects, hence on \(J\). This verifies the remaining associativity axiom. All conditions in (1.1) are now checked, and the maps (2.2) recover exactly the original data on invertibles. The correspondence is bijective.
\end{proof}

\subsection{Solving the cocycles in every finite simple factor}
Write \(J\) as a finite orthogonal direct sum of simple EJAs, using the usual Jordan classification \cite[Chapters III--V]{FK}. We solve the conditions of Theorem~\ref{thm:eja} without any continuity restriction.

\subsection{Simple rank at least three: the multiplication-field constraint}
By the classification, a simple rank-\(r\ge3\) factor is \(H_r(D)\) for \(D=\R,\C,\Hh\), or \(H_3(\Oo)\) (rank three only). Its product is \((xy+yx)/2\), even in the octonionic case, where only products of two matrices are used. The standard diagonal frame is \(e_i=E_{ii}\). For distinct \emph{ordered} indices \(i,j\), denote by \(X_{ij}(z)=z E_{ij}+\bar z E_{ji}\) the corresponding Peirce entry; \(X_{ji}(z)=X_{ij}(\bar z)\). For distinct \(i,j,k\), directly multiplying the two matrices gives
\[
 X_{ij}(x)\op X_{jk}(y)=\tfrac12 X_{ik}(xy).
 \tag{4.1}
\]
The formula has no implicit three-factor association.

For \(t\in\R\), define
\[
 d_{i,t}=\exp(t)e_i+1-e_i,\qquad \gamma_{i,t}=\alpha_{d_{i,t}}.
\]
The map \(\gamma_{i,t}\) fixes all diagonal idempotents and every off-diagonal Peirce space \(J_{jk}\) with \(i\notin\{j,k\}\) pointwise. Indeed the corresponding whole complementary corner operator-commutes with \(d_{i,t}\). It preserves every \(J_{ij}\) since it fixes the frame. Let \(F_{ij}\) be its induced real-linear isometry on \(D\) in the \(i\)-to-\(j\) coordinate: isometry follows from trace-inner-product preservation and the norm identity \(\|X_{ij}(x)\|_2^2=2|x|^2\). Keeping \(i,t\) fixed, apply \(\gamma_{i,t}\) to (4.1). For any distinct \(j,k\ne i\), the equality of \(ik\) entries gives
\[
 F_{ik}(xy)=F_{ij}(x)y \qquad(x,y\in D).
 \tag{4.2}
\]
Taking \(y=1\) gives \(F_{ik}=F_{ij}\) under these coordinates; taking \(x=1\) shows this common map is left multiplication \(F_{ij}(y)=u_i(t)y\) with \(|u_i(t)|=1\). Substitution gives
\[
 u_i(t)(xy)=(u_i(t)x)y\quad\text{for every }x,y\in D.
 \tag{4.3}
\]
This proves that \(u_i(t)\) lies in the left nucleus, not merely that a triality-compatible choice exists on a particular vector.

For \(D=\Oo\) the left nucleus consists of real scalars. For an explicit check, use the Cayley--Dickson coordinates \((a,b)\in\Hh\oplus\Hh\) with
\((a,b)(c,d)=(ac-\bar d b,\,d a+b\bar c)\).
If \((a,b)\) satisfies (4.3), put \(x=(i,0),y=(j,0)\), where \(ij=k\) are the quaternion units. The two sides have second components \(-bk\) and \(bk\); hence \(b=0\). Put next \(x=(0,1),y=(c,0)\) for arbitrary quaternion \(c\). The two second components are \(\bar c a\) and \(a\bar c\). Equality for every \(c\) gives \(a\in\R\). Thus \(u_i(t)=\pm1\).

For \(D=\R,\C,\Hh\), use the additional equal-eigenvalue test. The product \(d_{i,t}\op d_{j,t}\) has equal eigenvalues \(\exp(t)\) on the \(i,j\) corner. That corner is in its operator commutant. By (2.3) its phase is \(\gamma_{i,t}\gamma_{j,t}\); on \(X_{ij}(x)\) the two actions are left multiplication by \(u_i(t)\) and right multiplication by \(\overline{u_j(t)}\) (the latter follows from reversing the ordered Peirce coordinate). Hence
\[
 u_i(t)x\overline{u_j(t)}=x\quad\text{for every }x\in D.
 \tag{4.4}
\]
Putting \(x=1\) gives \(u_i(t)=u_j(t)\). The remaining equations show this common unit belongs to the center of \(D\). For \(D=\R,\Hh\) it is again \(\pm1\). This argument proves scalarity on the \emph{whole} Peirce space, not merely on one real entry.

For \(D=\R,\Hh,\Oo\), every \(\gamma_{i,t}\) now has square equal to the identity. But \(d_{i,t}=d_{i,t/2}^2\) and (2.3) gives \(\gamma_{i,t}=\gamma_{i,t/2}^2\). Thus all these phase maps are trivial. Every invertible diagonal positive element \(\sum_i\lambda_i e_i\) is the operator-commuting product of \(d_{i,\log\lambda_i}\), giving trivial phase on the full diagonal algebra.

For an arbitrary Jordan frame, these same coordinates are valid after a Jordan automorphism taking the frame to the standard frame (frame transitivity for simple EJAs; \cite[Chapter IV]{FK}). This does not require the SEA itself to be invariant. More explicitly, transporting the candidate \(\alpha\)-family by such an automorphism gives another family satisfying (2.2)--(2.3); the diagonal argument then applies to that family's diagonal element and transports back. The spectral theorem diagonalizes every positive invertible element in a frame. Consequently all phases are trivial in these three rank-at-least-three types, and (3.1) gives the standard quadratic product on all effects.

\subsection{Complex matrices: one global character in rank at least three}
For \(D=\C\), (4.4) gives a common unit \(u_i(t)=\chi_F(t)\) for all the indices of any fixed frame \(F\). The identity \(\gamma_{i,s+t}=\gamma_{i,s}\gamma_{i,t}\) gives the multiplicative character law \(\chi_F(s+t)=\chi_F(s)\chi_F(t)\) by examining any \(J_{ij}\), \(j\ne i\). In particular no continuity or measurability has been assumed. For a diagonal positive invertible \(a=\sum_i\lambda_i e_i\) the phase is conjugation by the diagonal unitary with entries \(\chi_F(\log\lambda_i)\), modulo a scalar phase; this follows by factorizing \(a\) into the \(d_{i,\log\lambda_i}\)'s. The calculation on the entire Peirce decomposition already excludes transpose-type anti-automorphisms. Equivalently the general unital order automorphism of \(H_r(\C)\) is of ordinary or transpose type, and \(\alpha_a=\alpha_{\sqrt a}^2\) excludes the latter without any continuity assumption.

For any two maximal abelian matrix algebras with a common nonzero proper projection \(p\), the common element \(d_{p,t}=\exp(t)p+1-p\) belongs to both. In either frame formula, its phase is the action of \(\chi_F(t)p+1-p\) by conjugation. On the actual nonzero cross corner \(pM_r(\C)(1-p)\), the complex multiplier is \(\chi_F(t)\). This can be tested by the effect with a small Hermitian cross-corner part; equivalently it follows from equality of the two Jordan automorphisms on all Hermitian matrices. Equality of the phase for the common element forces equality of the two characters on all real \(t\).

It remains to compare arbitrary frames. An arbitrary unitary change of orthonormal basis factors into finitely many elementary two-coordinate unitaries and a diagonal unitary, by ordinary Givens elimination: successively eliminate the below-diagonal entries of each column by unitary rotations of its two entries until the residual unitary is diagonal. Reversing these steps gives the factorization. Build the intermediate bases by replacing just the two involved basis vectors at each step (the residual diagonal phase leaves the maximal abelian algebra unchanged). For \(r\ge3\), consecutive bases share at least one untouched line, a nonzero proper shared projection. All maximal abelian algebras therefore have the same character \(\chi\). The equality of characters is a consequence of overlaps, not an assumption of basis covariance or a continuous choice of bases.

For all positive effects, including singular ones, the resulting formula is
\[
 a\circ b=f_\chi(a)b\,f_\chi(a)^*,\qquad
 f_\chi(t)=
 \begin{cases}
 \sqrt t\,\chi(\log t),&t>0,\\
 0,&t=0.
 \end{cases}
 \tag{4.5}
\]
The formula uses finite spectral evaluation only. It follows at singular effects from (3.1), by multiplying the phase of \(\widehat a\) by \(\sqrt a\) on its support and removing the complementary zero part. In particular the amplitude tends to zero in absolute value at zero even for discontinuous characters. Conversely every group homomorphism \(\chi:(\R,+)\to\mathbb T\) gives such a family of invertible automorphisms, fixing each matrix commutant pointwise; multiplicativity on commuting positive invertibles follows by simultaneous spectral diagonalization, and scaling changes only a common scalar phase. Hence it yields all SEA axioms by Theorem~\ref{thm:eja}. Different characters are distinct products, since the positive invertible rescaling of \(d_{p,t}\) acts on a cross-corner component with relative phase \(\chi(t)\), and that component can be observed by a Hermitian second effect. Thus (4.5) is an actual bijective parametrization, not an equivalence only up to a possible unknown extra phase.

If first-coordinate norm continuity is imposed, then for a fixed rank-one projection \(p\) the preceding cross-corner test at \(d_{p,t}/\|d_{p,t}\|\) forces continuity of \(\chi\) in \(t\), in particular at zero. A continuous character of the additive real group is uniquely \(\chi(t)=\exp(ist)\), \(s\in\R\) (lift locally to a real angle and use the continuous Cauchy equation). Conversely such \(f_\chi(t)\) is continuous on \([0,1]\), including zero, so continuous matrix functional calculus yields first-coordinate norm continuity of the product. This gives exactly the one-real-parameter logarithmic phase family in rank at least three. The finite-dimensional classification itself does not require the regularity.

\subsection{Rank two: independent spin-axis homomorphisms}
A simple rank-two EJA is the spin factor
\(J=\R\oplus V\), for a real Hilbert space \(V\) of finite dimension \(d\ge2\), with
\[
 (s,x)\op(t,y)=(st+\langle x,y\rangle,\ sy+tx).
\]
The unit is \((1,0)\); the spectrum of \((s,x)\) is \(s\pm\|x\|\). Jordan automorphisms have the form \((s,x)\mapsto(s,Rx)\) with \(R\in O(V)\): they preserve the trace \(2s\) and squares, hence restrict to orthogonal maps, and the displayed law gives the converse. Two elements operator-commute if and only if their vector parts are linearly dependent. Indeed the commutator of their multiplication operators vanishes precisely if the rank-two skew expression \(x y^T-y x^T\) is zero. This also shows that the commutant of a nonscalar element is the two-dimensional span of its spectral idempotents.

For each unoriented axis \(\ell\subset V\), choose temporarily a unit vector \(v\) on it. Its spectral idempotents are \(p_\pm=(1,\pm v)/2\). The phase for positive invertible \(a=\lambda_+ p_++\lambda_- p_-\) fixes the axis pointwise and is an arbitrary orthogonal transformation on \(\ell^\perp\). By the scaling identity it depends only on \(t=\log(\lambda_+/\lambda_-)\), and the commuting cocycle states exactly that
\[
 R_{\ell}:\;(\R,+)\longrightarrow O(\ell^\perp)
 \tag{4.6}
\]
is a group homomorphism. Choosing \(-v\) instead of \(v\) means replace \(t\) by \(-t\) and use \(R_{-v}(s)=R_v(-s)\). Scalar effects have the identity phase. If two non-scalar elements from different axes are considered, they do not operator-commute, so no additional commuting-cocycle relations are imposed between their homomorphisms. Products on the same axis that become scalar correspond exactly to the sum of the two parameters being zero; (4.6) supplies the identity in that case.

Conversely arbitrary independent homomorphisms (4.6), with that orientation convention, satisfy all invertible data conditions, and give every SEA by Theorem~\ref{thm:eja}. Singular effects have rank one or zero. Formula (3.1) gives a trivial relative action on their one-dimensional support, since the phase fixes their spectral line; no additional data can be assigned at the singular boundary. This holds also for \(H_2(\C)\), whose spin-vector space has dimension three. On the two-dimensional perpendicular plane the image of any homomorphism from the divisible group \(\R\) lies in \(SO(2)\), since \(\det R_\ell(t)=\det(R_\ell(t/2)^2)=1\). Equivalently there are independent circle characters on the maximal abelian \emph{unoriented} axes of a qubit, with the spectral formula in (4.5) using that axis's character. Reversing \(p_+,p_-\) gives the inverse ratio argument and the same product; no labeled-outcome ambiguity remains.

For completeness the qubit norm-continuous subclass has exactly one continuous real function \(s(\ell)\) on the real projective plane of axes. For each fixed axis, norm continuity of left maps on invertible effects implies continuity of the cross-corner phase character, hence \(\chi_\ell(t)=\exp(is(\ell)t)\). To see that the exponent varies continuously, take a sequence \(\ell_n\to\ell\) and choose locally continuous oriented eigenbases. If \(|s(\ell_n)|\to\infty\) along a subsequence, set \(t_n=\pi/|s(\ell_n)|\) and evaluate the left map on \(d_{p_n,t_n}/\|d_{p_n,t_n}\|\), which tends to \(1\). A unit-size off-diagonal cross-corner test (or the converging associated Hermitian effect) has phase \(-1\) on every subsequence, contradicting continuity at the unit. Thus the exponents are locally bounded. Any convergent subsequence of the exponents to \(s_0\), tested at a fixed real parameter \(t\), gives \(\exp(is_0t)=\exp(is(\ell)t)\) for every \(t\); hence \(s_0=s(\ell)\). Sequential continuity on the compact axis space proves continuity and boundedness. Conversely continuous \(s\) is bounded. Around a nonscalar positive effect, spectral lines vary continuously locally; the functions \(\sqrt{\lambda}\exp(is(\ell)\log\lambda)\) are continuous jointly on positive eigenvalues and extend uniformly to zero by the modulus \(\sqrt{\lambda}\). At a nonzero scalar effect, both eigenvalues tend to the same positive scalar and their relative phase tends uniformly to \(1\) because \(s(\ell)\) is bounded. At zero, \(\|L_a\|\le\|a\|\). These cover all effects and show first-coordinate norm continuity. A global continuous phase function on chosen eigenvectors is not needed.

\subsection{Rank one and finite direct products}
On \(\R\), every unital Jordan automorphism is the identity; the SEA product is ordinary multiplication. In any finite product of simple EJAs \(J=\bigoplus_i J_i\), the central idempotents operator-commute with all elements and hence are fixed by every phase. This makes each phase component-preserving. An arbitrary positive invertible \(a=(a_i)\) is the operator-commuting product of \(a^{(i)}=(1,\ldots,a_i,\ldots,1)\). The phase of \(a^{(i)}\) is the identity on all \(j\ne i\) summands, since each of their elements belongs to its operator commutant. Multiplicativity therefore proves that \(\alpha_a\) is the product of independent component phase families evaluated on \(a_i\). Formula (3.1) propagates this exactly to singular effects, and independent component products satisfy every SEA axiom.

Together these arguments establish the following exhaustive classification (with the overlapping low-rank matrix cases classified by their actual rank).
\begin{theorem}[Explicit finite-EJA parameters]\label{thm:all}
For any finite-dimensional Euclidean Jordan effect interval with its sharp quadratic actions, all convex SEA products are exactly the direct products of the following choices on the simple factors.
\[
\begin{array}{ll}
\toprule
\text{simple factor}&\text{exact phase parameters}\\
\midrule
\R,\ H_r(\R),H_r(\Hh)\ (r\ge3),\ H_3(\Oo)&
           \text{none (standard product only)}\\
H_r(\C),\ r\ge3&\text{one group character }\R\to\mathbb T\\
\R\oplus V,\ \text{rank two}&
  \text{homomorphism }\R\to O(\ell^\perp)\text{ for each axis }\ell\\
\bottomrule
\end{array}
\]
Rank-two orientation is as in (4.6). Distinct parameters give distinct products. The real and quaternionic rank-two matrix algebras are spin factors and are \emph{not} inadvertently included in the rank-at-least-three uniqueness assertion.
\end{theorem}
The proof of the spin-factor result also works for an infinite-dimensional real Hilbert spin factor: every element has a two-point Jordan spectral resolution, the inner product above admits an associative Hilbert trace form, and the support and Peirce computations in Theorem~\ref{thm:eja} use only that two-point resolution and the Hilbert Cauchy--Schwarz inequality. Thus the parameterization is valid there too. This separate observation is not an assertion about all JBW factors.

\section{Atomicity, normality and completion}
The normal SEA theorem of Westerbaan--Westerbaan--van de Wetering
\cite[Cor.~36, Cor.~37, Prop.~62 and Thm.~64]{SEA-Normal} identifies
three parts: complete Boolean, convex normal, and purely almost-convex.
Inside the bicommutant of one element there is a commutative directed-complete
effect monoid of continuous functions on a suitable extremally
disconnected compact space with a Boolean summand. Corollary~37
gives unique square roots of effects. This is an example of a local
commutative theorem enabling a global statement about roots:
a competing root commutes with the original element and is compared
within the appropriate commutative structure. Theorem~68 shows that
the purely almost-convex type disappears when the designated halves
commute. The hypothesis is not the same as merely having a half in
each interval.

The difference between arbitrary SEAs and normal ones is reflected by
the counterexamples to sharp domination and root uniqueness
\cite{SEA-SharpDom,SEA-Root}. Sequential products on arbitrary partial
algebras need not extend to their order completions: even preservation
of the additive structure is nontrivial, before imposing commuting
associativity. Thus a completion question requires a specified
embedding, a proof of the new partial-sum domain, and a compatible
family of left maps. Merely completing the underlying poset does not
supply any of these.

\subsection{Explicit phase reconstruction on arbitrary JBW-algebras}
The following portion of the independently checked FRT013 report
\cite{FRT013} provides the exact singular-boundary argument, with one
extra test for general (potentially diffusely spectral) JBW-algebras.
The proof is not a general result for projectionless JB-algebras.

The following additional result treats arbitrary, potentially diffusely spectral JBW-algebras. It determines the singular boundary from the phases and isolates one extra check in the phase data. Unlike the finite-dimensional theorem, it does not assert that the no-spurious-commutation condition is automatic for every JBW cocycle.

For an effect \(a\), put \(p_n=1_{[1/n,1]}(a)\) and \(a_n=Q_{p_n}a+1-p_n>0\), allowing \(p_n=0\) and using \(a_n=1\) then. Given only maps \(\alpha_d\) satisfying (2.2)--(2.3) on positive invertibles, define
\[
 X_{a,n}(b)=Q_{\sqrt a\op p_n}\alpha_{a_n}(b),\qquad
 L^\alpha_a(b)=\lim_{n\to\infty}X_{a,n}(b). \tag{5.1}
\]
The right formula is a norm limit, as follows.

\begin{lemma}[Exact cutoff extension]\label{lem:cut}
For arbitrary JBW-algebras, (5.1) exists in operator norm as a sequence of bounded linear maps in \(b\), with \(0\le X_{a,n}(b)\le a\) for effects \(b\). If \(q\mid_J a\) is a projection with \(Q_q a\ge \delta q\) for some \(\delta>0\), then for \(h=Q_q a+1-q\) we have
\[
 Q_q L^\alpha_a=Q_q Q_{\sqrt h}\alpha_h,\qquad
 Q_q L^\alpha_a=L^\alpha_a Q_q.
 \tag{5.2}
\]
More generally the last commuting identity holds for every \(q\mid_J a\).
For any genuine convex SEA with the stipulated sharp actions, its left maps are exactly (5.1).
\end{lemma}
\begin{proof}
For \(m\ge n\), the invertible ratio \(a_m\op a_n^{-1}\) operator-commutes with \(a_n\) and equals the unit inside \(p_n\); therefore its phase fixes \(Q_{p_n}J\) pointwise. Both automorphisms fix \(p_n\), so \(Q_{p_n}\alpha_{a_m}=Q_{p_n}\alpha_{a_n}\). As in Lemma~\ref{lem:corner}, this gives \(Q_{p_n}X_{a,m}=X_{a,n}\). Subtract the two quadratic maps after that compression, applying both to \(\alpha_{a_m}(b)\). For \(u=\sqrt a\op p_m,\ v=\sqrt a\op p_n\), \(\|u\|,\|v\|\le1\), \(\|u-v\|\le n^{-1/2}\). The quadratic polynomial and \(\|T_x\|\le\|x\|\) give
\[
 \|Q_u-Q_v\|\le 3(\|u\|+\|v\|)\|u-v\|
 \le 6 n^{-1/2}.
\]
Indeed \(T_u^2-T_v^2=T_u(T_u-T_v)+(T_u-T_v)T_v\), and
\(\|u^2-v^2\|\le(\|u\|+\|v\|)\|u-v\|\). The automorphism is an order-unit isometry. This proves uniform Cauchy convergence of the maps. Positivity and \(X_{a,n}(1)=Q_{p_n}a\to a\) give \(L^\alpha_a\ge0,\ L^\alpha_a(1)=a\).

For \(q\) as in (5.2), \(q\le p_n\) for \(1/n\le\delta\). Then \(a_n\op h^{-1}\) equals the unit on the corner \(q\), is invertible, and operator-commutes with \(h,q\). The same ratio argument gives \(Q_q\alpha_{a_n}=Q_q\alpha_h\); the quadratic maps compressed to \(q\) agree, proving (5.2). All maps \(X_{a,n}\) commute with \(Q_q\) if \(q\mid_J a\), by operator commutation of the spectral cutoffs and fixation of \(q\); hence their norm limit does too.

For necessity, a genuine SEA has (2.2)--(2.3) by Lemma~\ref{lem:inv}. It satisfies \(Q_{p_n}L_a=L_{Q_{p_n}a}=Q_{p_n}L_{a_n}=X_{a,n}\) by (1.1), since \(p_n\) commutes sequentially with \(a,a_n\), and the two corner effects agree. For \(0\le b\le1\), \(x=L_a(b)\) satisfies \(0\le x\le a\). Let \(s=s(a)\). Then \(x\) is in \(Q_sJ\) by positivity (the face cut by \(s\)); \(p_n\) increases to \(s\). The following norm argument directly proves convergence: \(0\le Q_{1-p_n}x\le Q_{1-p_n}a\le n^{-1}(1-p_n)\); the Peirce half-component of a positive \(x\) bounded by \(1\) has norm tending to zero as the complementary compression tends to zero (in the two-generated special JB subalgebra of \(x,p_n\), use the positive \(2\times2\) block-matrix estimate \(\|p_n x(1-p_n)\|\le\sqrt{\|Q_{p_n}x\|\|Q_{1-p_n}x\|}\)). This two-generated subalgebra is special by the Shirshov--Cohn theorem for JB-algebras \cite[Thm.~3.5]{SEA-Commute}; the norm and Peirce components are inherited in its faithful JC representation. Thus \(Q_{p_n}x\to x\) even in norm. The limit in (5.1) reconstructs the actual map on all effects, hence on their real span.
\end{proof}

 \begin{lemma}[All stipulated JBW SEA commutations are standard]\label{lem:jbwcomm}
For every convex SEA satisfying (1.2) on a JBW effect interval, each left map \(L_b\) is normal, and \(a\mid_\circ b\) implies \(a\mid_J b\).
\end{lemma}
\begin{proof}
Every positive bounded linear order automorphism of a JBW-algebra with positive inverse preserves bounded increasing suprema: both it and its inverse preserve order. Hence the Jordan automorphisms in (5.1) are normal. Every quadratic map of a JBW-algebra is normal as well, by separate weak-star continuity of the product. Thus each \(X_{b,n}\) is a bounded weak-star continuous linear map. Their operator-norm limit, which is \(L_b\) by Lemma~\ref{lem:cut}, is weak-star continuous: the corresponding bounded maps on the predual form an operator-norm Cauchy sequence of the same norm differences; the limit's adjoint is exactly \(L_b\).

If \(a\mid_\circ b\), every Jordan polynomial effect in \(a\) belongs to the sequential commutant of \(b\). Indeed all powers are sequential powers by the forward half of Lemma~\ref{lem:c}, and the finite linear-combination argument of that lemma uses no dimension assumption. Such effects \(f(a)\) obey
\(0\le L_b(f(a))=L_{f(a)}(b)\le f(a)\).
Every continuous function \(f:[0,1]\to[0,1]\) is uniformly approximable by polynomials taking values in \([0,1]\) there (for example its Bernstein polynomials). By norm continuity of the positive linear map \(L_b\) and the closed positive cone, \(0\le L_b(f(a))\le f(a)\) for every such continuous function. Crucially this inference does not require \(f(a)\) to commute sequentially with \(b\), nor continuity of \(L_{f(a)}\) in \(f(a)\).

For each spectral threshold \(t\in[0,1]\) use the continuous functions \(f_k(x)=\max(0,1-k(t-x)_+)\), decreasing pointwise to \(\mathbf{1}_{[t,1]}(x)\). Their complements increase to the complementary indicator. Normality of \(L_b\) and order limits in the common spectral JBW algebra give \(0\le L_b(p)\le p\) and \(0\le L_b(1-p)\le1-p\) for \(p=\mathbf{1}_{[t,1]}(a)\). Since \(b=L_b(p)+L_b(1-p)\), it has only Peirce 1 and 0 components with respect to \(p\); equivalently \(b\mid_J p\). All spectral step functions of \(a\) belong to the Jordan operator commutant of \(b\), and their norm limits include \(a\). Hence \(b\mid_J a\), as required.
\end{proof}

Thus the no-accidental-equality condition is necessary for every genuine SEA on a JBW-algebra, whether or not normality was initially required. We now give the exact phase-data test. The separate issue whether this test follows from the invertible cocycle alone on all JBW-algebras is not claimed.

\begin{theorem}[Exact JBW phase-data criterion]\label{thm:jbw}
Suppose \(J\) is JBW. The phase families (2.2)--(2.3) together with the explicit cutdown test
\[
 a\not\mid_J b
 \quad\Longrightarrow\quad
 \lim_n X_{a,n}(b)\ne \lim_n X_{b,n}(a)
 \qquad(a,b\in E) \tag{5.3}
\]
are in bijection with all convex SEA products on \(J\) satisfying (1.2). Every such SEA is automatically normal in the second argument, has standard operator commutation, and is uniquely determined by its invertible phase family.
\end{theorem}
\begin{proof}
Necessity and injectivity follow from Lemmas~\ref{lem:inv}, \ref{lem:cut} and \ref{lem:jbwcomm}. For sufficiency define \(L_a^\alpha\) by (5.1). It is positive, linear, normalized, and sharp maps are \(Q_p\) since the corresponding \(a_n=1\) for every \(n\) and \(p_n=p\) for a projection. For \(\lambda>0\), the cutoffs \(q\) in a region where both \(a,\lambda a\) have a positive lower bound give the same two extensions as in the finite proof: \(h_{\lambda a}=h_a\op(\lambda q+1-q)\), with the phase of the second factor acting identically on \(Q_qJ\). Hence (5.2) implies \(Q_qL^\alpha_{\lambda a}=\lambda Q_qL^\alpha_a\). Take \(q\) to increase to the support of \(a\) using spectral cutoffs. The norm cutoff estimate at the end of Lemma~\ref{lem:cut} for outputs dominated by a multiple of \(a\) gives the full identity. This proves scalar homogeneity, including the trivial zero case.

For \(a\mid_J b\) the automorphisms \(\alpha_{a_n}\) fix \(b\), and the compressed ordinary products converge to \(a\op b\); thus ordinary commuting pairs multiply ordinarily. The added explicit test (5.3) makes the converse hold. For the zero axiom, if \(L^\alpha_a(b)=0\), then \(Q_{p_n}Q_{\sqrt{a_n}}\alpha_{a_n}(b)=0\) by (5.2). Since the invertible factors and their inverses commute with \(Q_{p_n}\), this implies \(Q_{p_n}b=0\). For positive \(b\) this forces \(b\) into the Peirce zero corner for \(p_n\), which can be seen from the same two-generated positive block estimate as above. Hence \(b\mid_J p_n\) with product zero for every \(n\). By the weak-star-closed operator commutant and separate weak-star continuity, the support limit gives \(b\mid_J s(a)\) and \(b\op s(a)=0\); the Peirce zero corner then gives \(a\mid_J b\) and \(a\op b=0\). So \(L_b^\alpha(a)=0\).

Complement and common-commuter sum axioms hold by operator commutation. For the common-commuter product axiom, if \(c\mid_J a,b\), then \(c\mid_J a_n\) and \(\alpha_{a_n}\) fixes \(c\). All \(X_{a,n}(b)\) lie in its Jordan operator commutant, which is norm closed. Thus \(L_a^\alpha(b)\) also lies there.

For the remaining associativity, let \(a\mid_J b\), \(c=a\op b\), and \(q_n=p_n(a)\op p_n(b)\), the product of commuting cutoff idempotents. These increase to \(s(c)\). They commute with \(a,b,c\), and each restricts all three to positive invertible elements of the corner when nonzero, with \(Q_{q_n}a,Q_{q_n}b\ge n^{-1}q_n\), \(Q_{q_n}c\ge n^{-2}q_n\). Their extensions
\(a'=Q_{q_n}a+1-q_n,\ b'=Q_{q_n}b+1-q_n,\ c'=Q_{q_n}c+1-q_n\)
operator-commute and \(a'\op b'=c'\). Exactly as in the finite proof, (5.2) and invertible multiplicativity give \(Q_{q_n}L^\alpha_a L^\alpha_b=Q_{q_n}L^\alpha_c\). For an effect input \(z\), both outputs are positive and bounded by \(c\) (ordinary multiplication for the commuting pair). On the complementary corner of \(q_n\) the product \(c\) has norm at most \(1/n\), since one of \(a,b\) is below that threshold there within their common spectral resolution. The positive block norm argument of Lemma~\ref{lem:cut} removes the corner compressions by norm convergence. The full associativity on commuting pairs follows. All axioms, including the convex scalar action, are checked.
\end{proof}

The explicit unequal-limit test (5.3) is an extra condition on the phase parameters, not a claim that general noncommutative cocycles automatically exclude every spurious equality on infinite Jordan models. The positive directions of all SEA axioms, and the reconstruction of the singular maps, require no additional unknown operation. Nor does (5.1) reconstruct a projectionless JB-algebra by introducing cutoff projections that are not in it. Consequently the general JBW result supplements, rather than falsely extends, the complete finite-EJA answer.

\section{Decision problems and dimension-sensitive complexity}
For finite tables in the bare signature, validity of the SEA axioms is
decidable by enumerating all arguments and checking both the value and
domain conditions. Since genuine finite SEAs are Boolean, this
procedure does not enumerate non-Boolean quantum effect intervals.
A finite algebra presentation can require infinite models even when its
syntax is finite; searches of finite tables are not a completeness
argument. The fixed-dimensional standard matrix procedure of Section~10
is another complete algorithm on a restricted class. Its complexity
requires an explicit encoding of the dimension, the coefficients, and the
term graph; no unrestricted SEA complexity claim follows from it.

\subsection{Linear words versus support geometry}

For positive matrices in the standard product, write $K_A=\sqrt A$ and $L_A(X)=K_AXK_A^*$. For a word $w=a_1\cdots a_m$ acting on an input effect $C$, let
\[
L_w=L_{A_1}\cdots L_{A_m},\qquad K_w=K_{A_1}\cdots K_{A_m}.
\]
Then $L_w(C)=K_wCK_w^*$, so the support is the projection onto $\operatorname{ran}(K_w C^{1/2})$ (its closure in infinite dimension). If all factors and $C$ are invertible in finite dimension, all supports are the identity; such examples cannot witness nontrivial range separation.

\begin{proposition}
For two fixed tuples of effects on complex spaces of dimensions $d_1,d_2$, suppose the observation of each word is a fixed linear functional of the resulting effect from a fixed input in each model. If the scalar observations coincide for every word of length at most $d_1^2+d_2^2-1$, then they coincide for every word.
\end{proposition}
\begin{proof}
Put the two real self-adjoint matrix spaces in direct sum, of dimension $D=d_1^2+d_2^2$. Starting with the pair of fixed input effects, close its linear span under the paired left maps. Let $V_k$ span all images by words of length at most $k$. If $V_k=V_{k+1}$ then every paired map preserves this subspace, hence no later word enlarges it. Otherwise the dimension increases by at least one. From dimension at most one at $k=0$ (zero input is immediate), stabilization occurs by $D-1$. The difference observation is a linear functional, zero on $V_{D-1}$ by hypothesis; it vanishes on the eventual span.
\end{proof}
This elementary finite-state linear-algebra bound does not determine nonlinear ranks, support joins, actual range containment, or free SEA identities. It prevents choosing a long linear-observation separation target that is already bounded by dimension.
A rank or range observation is nonlinear. For example invertible left
factors preserve rank, although they can move the range to a different
subspace. A rank-equality guard can be written as equality of minors of
two concatenated column arrays. For a fixed word over rationally
specified matrices these conditions have a semialgebraic formulation;
an unbounded word length requires a separate stabilization argument.
Noetherianity of the polynomial ring controls ideals but not arbitrary
sequences of semialgebraic sets with alternating inequalities,
nor does equivalence of two fixed scalar observations guarantee equality
of their supports. The obstruction has to be made explicit so that
computational experiments do not simply witness the linear bound.

For temporal inequalities the situation differs again. Budroni et al.
\cite{SEA-Temporal} bound moment matrices of sequential projective
measurements, exploiting the algebraic identities associated with
ordered words and their temporal correlations. These are specific
operator moments, not arbitrary SEA term evaluations. An algorithm
with a fixed finite degree of words gives a necessary bound; the
passage to an exact unrestricted model may require a completeness or
convergence theorem for the chosen operator language.

\section{Categories, duality and partial computation}
An effectus represents partial tests and state transformations as
morphisms. Cho et al.\ \cite{SEA-Effectus} construct sequential operations
through assert maps under additional structure, and Cho \cite{SEA-Cho}
distinguishes total and partial computations categorically. This
explains why the algebra of predicates is one layer in a much larger
structure. Composition of transformations is associative; a binary
predicate-level product selected by assert maps need not be associative
without a compatibility premise. A category of positive maps between
ordered spaces and a category of completely positive maps between
operator algebras must be distinguished. The latter is required for
arbitrary auxiliary systems in the standard quantum setting.

The expectation monad of Jacobs--Mandemaker \cite{SEA-Expectation}
describes state-effect duality through suitable ordered convex spaces.
The covariance of a left positive map is dual to its pullback or
pushforward on unnormalized states depending on whether one uses
Schr\"odinger or Heisenberg pictures. This duality determines a linear
map from all its probability pairings, but does not determine which map
should be associated with a chosen effect. The categorical unit-interval
construction \cite{SEA-VDW} specifies hypotheses under which scalar
probabilities are unique; the deterministic/probabilistic dichotomy in
countably additive effectus theory \cite{SEA-EffectusDichotomy} gives
explicit normalization and scalar alternatives. Neither is a theorem
that every normal SEA has a globally chosen real scalar field in the
bare signature.

Van de Wetering's PET reconstruction \cite{SEA-PET} works with pure
maps and additional dagger/effect-theoretic features. That is a
categorical route to quantum structure, distinct from merely postulating
a convex SEA. The value of such frameworks is to distinguish
constraints on transformations, scalars, supports and tensor
composition; a product derived from their axioms can be stronger than
an operation satisfying the bare algebraic conditions.

\section{Relations to lattice, Jordan and other effect structures}
A projection lattice is a sharp-event structure; an orthoalgebra
records orthogonal sums; the operator effect interval also contains
unsharp outcomes. Adding sequential multiplication goes in the opposite
direction from forgetting it:
\[
\begin{array}{ccc}
\text{operator algebra / JB-algebra}&\xrightarrow{\sqrt{\cdot}\ {\rm and}\ Q}&
  \text{standard convex SEA}\\
\downarrow\ {\rm projections}&&\downarrow\ {\rm forget}\ \circ\\
\text{sharp event structure}&\longrightarrow&\text{convex effect interval}.
\end{array}
\]
The diagram indicates constructions for the compatible concrete
models, not full functors on arbitrary morphism classes. In the
self-adjoint complex matrix model the Jordan product is
$(ab+ba)/2$; the sequential product is quadratic in the square root
of the first effect and linear in the second. In a JB-algebra
$Q_{\sqrt a}$ is defined intrinsically by the Jordan product; the
resulting standard SEA is established in \cite[Thm.~4.2]{SEA-Commute}.
The Albert algebra is an important nonassociative example: its
Jordan structure is not the symmetrized self-adjoint part of an
associative complex $C^*$-algebra, so a proof about all JB-algebras
cannot rely on one faithful global associative embedding.

In an orthoalgebra with a total SEA operation, every element is sharp.
Indeed $a\oplus a$ defined only at $a=0$ implies that there is no
nonzero common lower bound of $a$ and $a'$. Then the product is a
left compression onto a sharp interval. Whether such an expansion is
possible is a separate question from the existence of the orthoalgebra.
The finite case reduces to Boolean structures. Conversely the
sharp part of an SEA is closed under complement and defined sums
where the standard sharpness properties hold; it has not thereby
been shown to have a total lattice join or a Hilbert representation.
Normality and spectrality supply further structure only under the
specific hypotheses of Sections~9 and 12.

\section{States: additive probabilities and conditioned states}
A scalar state on an effect algebra is a map $\omega:E\to[0,1]$
preserving defined sums and unit. Positivity and additivity imply
monotonicity. In a convex interval, rational homogeneity and
monotonicity give real scalar homogeneity for states, so they extend
to normalized positive linear functionals on the spanned order-unit
space. Countable and directed additivity are extra conditions.

For each $a$ with $\omega(a)>0$ the sequentially conditioned state
is
\[
\omega_a(b)=\frac{\omega(a\circ b)}{\omega(a)}.
\]
It is normalized by the right unit and additive by S1.
If $\omega(a)=0$, every sequential effect afterward also has
probability zero since $a\circ b\le a$; a normalized conditional state
is then not determined. Iterated conditioning should not be identified
with conditioning on a binary product for noncommuting pairs.

\begin{proposition}
For $\omega(a)>0$ and $\omega(a\circ b)>0$,
$(\omega_a)_b(c)=\omega(a\circ(b\circ c))/\omega(a\circ b)$.
When $a\mid b$ this agrees with $\omega_{a\circ b}(c)$.
\end{proposition}
\begin{proof}
Apply the defining ratio twice, cancel $\omega(a)$, and use S4 in
the commuting case.
\end{proof}
Thus conditional probability obeys the iterated update rule for a
specific product but not necessarily the rule for a coarse-grained
predicate. An algebraic state does not determine the state update
unless the product is known.

In a finite-dimensional Hilbert effect interval, the effect version
of Gleason's theorem applies in dimension two as well as higher
dimensions. Busch \cite{SEA-Busch} and Caves--Fuchs--Manne--Renes
\cite{SEA-Caves} derive the density representation by extending
additive effect probabilities homogeneously to the positive cone,
then to a linear Hermitian functional. In finite dimension its
trace representative is positive of trace one. This differs from
the projection-only Gleason problem in dimension two. In infinite
dimension, normality of the state is required for the trace-class
form in the stated results; finitely additive states on a von
Neumann carrier may have singular parts. A normal product does not
force every scalar state to be normal.

The entropy of a partition in a sequential algebra \cite{SEA-Entropy}
takes conditional refinements via the product, not just abstract
classical weights. For a sharp binary test with outcomes $p,p'$,
the observed binary distribution is ordinary probability, while
the state after ignoring the measurement result is generally changed.
The partition maps used in entropy inequalities must retain this
operational distinction and their own compatibility assumptions.

\section{Probability: ordered joint laws and temporal correlations}
For finite measurements $A=(A_i)$ and $B=(B_j)$ with
$\bigoplus_i A_i=\bigoplus_j B_j=1$, the ordered pair
\[
C_{ij}=A_i\circ B_j
\]
is an effect-valued measurement: by S1, $\bigoplus_j C_{ij}=A_i$,
and summing first over $j$ then $i$ gives the unit. The second marginal
is $\bigoplus_i A_i\circ B_j$, not necessarily $B_j$.
The formula remains meaningful for an abstract SEA if sums are
defined at every step. It is the probability law of a sequential
experiment under $\omega$.

For projections $P,Q$ of rank one on a qubit, take the initial state
$Q$ and choose $P=\operatorname{diag}(1,0)$,
$Q=|+\rangle\langle+|$ where $|+\rangle=(1,1)^t/\sqrt2$.
First measuring $(P,I-P)$ and then $(Q,I-Q)$ yields
$\sum_i\operatorname{tr}(Q P_iQP_i)=1/2$ for the second event.
More generally for arbitrary rank-one $P,Q$ on a qubit this value
is $t^2+(1-t)^2$, where $t=\operatorname{tr}(PQ)$, since
$QPQ=tQ$ and $Q(I-P)Q=(1-t)Q$. The value $1/2$ requires
$t=1/2$. In contrast,
measuring $Q$ directly gives probability one. Thus the two marginal
laws differ even though both tests are sharp and each individual
outcome probability is well-defined. There is no contradiction with
ordinary probability: different experimental interventions yield
different joint laws.

Conditioned observables and dual sub-observables
\cite{SEA-Conditioned,SEA-Dual} generalize these formulas in the
specified finite operator frameworks. Additivity in the second
variable preserves right postprocessing; applying the left test
after postprocessing is not generally invariant because of
first-variable nonadditivity. Gudder's conditional effects
\cite{SEA-ConditionalEffects} explicitly represent conditional
probabilities by operations and their duals; the effect itself
need not specify a unique operation.

Temporally ordered correlations support useful witnesses of
nonclassicality, but their classical benchmarks require restrictions
on disturbances and memory. The moment bounds in \cite{SEA-Temporal},
the Leggett--Garg-based dimension-independent self-testing under specified
measurement assumptions in \cite{SEA-LGSelftest}, and contextuality
tests with explicit disturbance allowances in \cite{SEA-ContextDisturb}
examine different statistical constraints. Chanda et al.\
\cite[Thm.~1]{SEA-CanonicalLG} consider a qubit with coherent dynamics
and a designated energy constraint: the maximal canonical
Leggett--Garg value $3/2$ is attained exactly on the stated
energy-change locus $\delta=-\operatorname{tr}(\rho H)$. This is not
a theorem about all SEA states or a general lower bound on temporal
computation. Model-dependent assumptions must remain attached to
each inequality.

\section{Measurement: instruments, disturbance and fixed points}
A finite-dimensional quantum instrument is a family $(\mathcal I_i)$
of completely positive trace-nonincreasing maps whose sum is a
channel. Its associated effects are $A_i=\mathcal I_i^*(I)$; the
effect of subsequently measuring $B_j$ is $\mathcal I_i^*(B_j)$.
Thus the instrument carries more information than the POVM $(A_i)$.
For a L\"uders instrument this dual map is
$\mathcal I_i^*(B)=A_i^{1/2}BA_i^{1/2}$, giving the specific SEA
product. In the standard Hilbert theory, composition of instruments
reverses order on dual maps, a basic relation proved and extended
to output-dependent choices in
\cite{SEA-Measurement,SEA-InstrumentTheory,SEA-Combinations}.

For a fixed effect $A$ and fixed density $\sigma$, the operation
$\mathcal I(\rho)=\operatorname{tr}(\rho A)\sigma$ is completely
positive by a measure-and-prepare construction, with
$\mathcal I^*(B)=\operatorname{tr}(\sigma B)A$. Different $\sigma$
can therefore yield the same $A$ and different second tests.
Even among selective instruments, the map from POVMs to L\"uders
instruments is not affine. The extraction map $J$ sends an instrument to
its effects and the L\"uders assignment $K$ is a right inverse
$JK=\operatorname{id}$ \cite[Thms.~2.1--2.2]{SEA-Gudder2020b}.
For a rank-one $P$ and $Q=I-P$, the first effect of the mixture of
two projective binary POVMs $(P,Q)$ and $(Q,P)$ is $I/2$. Its
L\"uders map is $\rho\mapsto\rho/2$; the mixture of the corresponding
two selective L\"uders maps is
$\rho\mapsto(P\rho P+Q\rho Q)/2$. They differ whenever $\rho$ has
nonzero off-diagonal entries. This explicitly proves the
nonaffinity conclusion without assumptions about square roots of
sums. Relabelings of instrument outputs commute with extraction
of observables via trace sums \cite[Thm.~3.1]{SEA-Gudder2020c}.

\subsection{Finite-dimensional L\"uders disturbance theorem}
\begin{theorem}
Let $A_1,\ldots,A_m$ be a finite POVM on finite-dimensional $H$,
and $B=B^*$ an operator. Then
$\sum_i A_i^{1/2}BA_i^{1/2}=B$ iff every $[A_i,B]=0$.
\end{theorem}
\begin{proof}
The reverse implication follows by pulling $B$ through all
square roots and summing $A_i=I$. For the forward implication, put
$K_i=\sqrt{A_i}$. The finite trace identity gives
\[
\sum_i\|[K_i,B]\|_{\mathrm{HS}}^2
=2\operatorname{tr}(B^2)-2\operatorname{tr}\Bigl(B\sum_i K_iBK_i\Bigr)=0.
\]
Indeed expand each squared Hilbert--Schmidt norm, use cyclicity of
trace and $\sum_i K_i^2=I$. Every nonnegative term vanishes, so
$K_iB=BK_i$, hence $A_iB=BA_i$.
\end{proof}
This proof does not apply directly to infinite-dimensional
$B(H)$, where the trace may be infinite. Arias--Gheondea--Gudder
\cite{SEA-AGFixed} isolate conditions under which the fixed-point
space of an operation equals the commutant of its operation
elements, and exhibit failures in more general settings.
Liu--Wu \cite{SEA-LudersThree} provide a three-effect infinite-dimensional
L\"uders fixed-point counterexample. Their commutative-operation
case \cite{SEA-LudersComm} has a different positive result. These
distinctions prevent replacing general nondisturbance by a claim
of ordinary commutation in all models.

Heinosaari--Wolf \cite{SEA-Nondisturb} study nondisturbance when the
first measurement need not be the L\"uders instrument; the maps
available with given effects matter. Shen--Wu \cite{SEA-GeneralDisturb}
consider nondisturbance criteria for generalized products.
An instrument can be nondisturbing for a specified target even if
the selected POVM alone would not determine that behavior.
Heinosaari--Reitzner--Stano--Ziman \cite{SEA-OpCoexist} distinguish
coexistence of operations from coexistence of effects; the joint
object must be an actual instrument, not merely a positive operator
partition.

\subsection{A correction concerning time evolution of effects}
The arXiv version 2105.07046v1 of Gudder's \emph{Time evolution of
quantum effects} \cite{SEA-Time}, Theorem~3.1 and its proof after
equation (3.2), contains a support issue. Its stated equivalence
between constancy of the time-evolved sequential effect and the
alternative of commutation or a scalar multiple of a projection
does not hold as printed for singular effects in dimension at least
three. The spectral sum there skips the zero-eigenspace: the sum
over the other positive spectral projectors is $P-p_s$, with
$P=s(A)$, not $I-p_s$. The following complete finite-dimensional
calculation isolates the correct criterion.

\begin{proposition}
Let $A,B$ be finite-dimensional effects and $P=s(A)$. The family
$e^{-itA}\sqrt A B\sqrt A\,e^{itA}$ is constant in $t\in\mathbb R$
iff the restrictions of $A$ and $PBP$ to $PH$ commute.
\end{proposition}
\begin{proof}
Constancy is equivalent to $[A,\sqrt A B\sqrt A]=0$ by
differentiation at zero and the exponential calculus. The commutator
equals $\sqrt A[A,B]\sqrt A$. Its block on $PH$ is
$A_P^{1/2}[A_P,(PBP)|_{PH}]A_P^{1/2}$, and all other blocks
vanish. Since $A_P^{1/2}$ is invertible on $PH$, the block vanishes
exactly under the stated criterion.
\end{proof}
With
\[
A=\begin{pmatrix}1&0&0\\0&1/2&0\\0&0&0\end{pmatrix},\qquad
B=\tfrac12 I+\tfrac14(E_{13}+E_{31}),
\]
the eigenvalues of $B$ are $1/4,1/2,3/4$, so $B$ is an effect.
The sequential product equals $\operatorname{diag}(1/2,1/4,0)$,
hence the family is constant. However $[A,B]_{13}=1/4$ and
$A$ has two distinct positive eigenvalues, so is not a scalar
multiple of a projection. A version using the opposite signs in
the exponent has the same constant-family criterion.
Dimension three is minimal for this counterexample: in dimension
at most two, an invertible $A$ permits cancellation on all of $H$,
and a singular effect has rank at most one and is a scalar
multiple of a projection.
The correction is scoped to the identified arXiv version; no
claim of priority or error in a later unexamined edition is made.

\subsection{Compatibility and sequential realization}
Joint measurability means that a POVM is the collection of marginals
of one parent POVM. For two binary effects $A,B$, a joint POVM
exists iff a positive $C$ satisfies
$0\le C\le A,B$ and $A+B-I\le C$, since the four effects are
$C,A-C,B-C,I-A-B+C$. This exact positivity test underlies
\cite{SEA-Qubit,SEA-YuBinary}. It does not characterize L\"uders
nondisturbance. For example $A=(I+\eta Z)/2,B=(I+\eta X)/2$ with
$0<\eta\le1/\sqrt2$ are jointly measurable: the four effects
$(I+s\eta Z+t\eta X)/4$ are positive and sum to $I$; yet
$[A,B]\ne0$. Three orthogonal unbiased Bloch directions give
the different triple criterion in \cite{SEA-HRS}. Pairwise
joint measurability does not imply a triple joint model in
general. The hierarchy is not captured by commutation alone;
arbitrary finite compatibility relations and restrictions in
qubit models are studied in \cite{SEA-Kunjwal,SEA-Andrejic}.

Range coexistence is also weaker than joint measurability for
general multi-outcome POVMs \cite{SEA-CoexistNot}; extremal
discrete observables have a special positive result using minimal
dilations \cite{SEA-Extreme}. In the abstract EA framework sharp
and fuzzy observables are treated by \cite{SEA-Fuzzy}; fuzzification
and coarse graining do not amount to a choice of sequential
instrument. Heinosaari--Miyadera \cite{SEA-UniversalMeasurement}
prove universality of a designated sequential implementation for
jointly measurable observables, using dilation and a channel
postprocessing mechanism. This does not mean an arbitrary
fixed L\"uders instrument realizes every compatible second POVM.

Different sequential implementation problems concern physical
realizability and repeatability. Carmeli--Heinosaari--Toigo
\cite{SEA-Covariant} construct sequential measurements of
conjugate observables using covariant instruments; their
covariance assumptions are essential. Buscemi--D'Ariano--Perinotti
\cite{SEA-Repeat} exhibit perfectly repeatable nonorthogonal
measurements in infinite dimension, whereas the finite-dimensional
pure discrete setting is more restrictive. Approximate
repeatability and actualizability obey norm/eigenvalue
conditions \cite{SEA-ApproxRepeat}. Pellonp\"a\"a
\cite{SEA-Complete,SEA-Optimal} distinguishes complete measurements,
fine-grained outcome resolution and compatibility properties
via the multiplicity structure of instruments. Sau--Sedl\'ak
\cite{SEA-Realize} give a specific constructive two-step adaptive
realization theorem for arbitrary total instruments, with
ancilla and step tradeoffs tied to rank. These results are about
the richer instrument layer, not arbitrary SEA equality.

\section{Composition: tensor products, independence and local transport}
For finite independent standard operator systems, effects on separate
tensor factors commute. Their product satisfies
\[
(A\otimes I)\circ(I\otimes B)=A\otimes B,\qquad
(A\otimes B)\circ(C\otimes D)=(A\circ C)\otimes(B\circ D),
\]
by positivity and uniqueness of the tensor-product square root.
This is the basic compatibility test for a desired SEA composite.
It says nothing about composites of arbitrary abstract SEAs.
Gudder \cite[Thms.~3.1,3.3]{SEA-Tensor} constructs the tensor product
of a Boolean algebra with an arbitrary SEA in the appropriate
categories and provides a criterion in terms of tensoral pairs.
For the Boolean factor the Stone-space functions taking finitely
many effect values permit a pointwise sequential product.
It is crucial that the corresponding tensor object carries
compatible product data, not simply the universal additive
bimorphism. Lachman's EA tensor theory \cite{SEA-Lachman} shows
adjunction and universal group compatibility for bare EA tensors;
these are distinct from existence of cross-input sequential
products.

The local-tomographic self-composite theorem in \cite{SEA-Jordan}
is a structural restriction on finite-dimensional sequential
product spaces, not a proof that every composite is locally
tomographic. It uses the dimension and rank of the candidate
Jordan algebras and the preservation of sequential operations.
Real, quaternionic and exceptional systems require particular
care: the ordinary complex tensor product is not an abstract
universal construction for every Jordan-type input with retained
local dynamics. The challenge is to characterize existence under
specified embedding, state and multiplication requirements without
replacing the local structures by easier complex models.

Instrument tensor products provide operationally meaningful
composites, and the corresponding marginals can be derived from
trace-preservation \cite{SEA-InstrumentTheory}. But not every
positive map on local effect spaces is completely positive with
respect to a tensor extension. For example transpose preserves
positivity on a complex matrix carrier, whereas its partial
tensor action on a maximally entangled rank-one projection
produces a multiple of the swap, with negative antisymmetric
eigenvalue. This highlights why compatibility of sharp actions
on intersections of local intervals cannot by itself establish
positive, let alone completely positive, global extensions.

\section{Quantum information: compatibility resources and sequential protocols}
Quantum measurement incompatibility is a resource for steering and
other information tasks. Its comparison with a sequential product
requires care: the parent POVM tests compatibility of effects,
whereas a first measurement followed by a second test selects
an instrument. Strong device incompatibility \cite{SEA-Devices}
is defined in terms of joint instruments for operations and
channels; this includes but is not limited to POVM incompatibility.
Coherence constraints \cite{SEA-Coherence} supply instrument
realization bounds from the relevant coherence measures.
Incompatibility confined to a subspace \cite{SEA-Compression}
can be hidden or revealed by compression; the existence of a
parent POVM on a compressed carrier does not imply one on the
full carrier.

The mapping between steering and joint measurability
\cite{SEA-SteeringMapping,SEA-Steering2014} uses the support of a
bipartite reduced state. For an assemblage $(\sigma_{a|x})$
with reduced state $\rho$, the normalized effects on its support
are $\rho^{-1/2}\sigma_{a|x}\rho^{-1/2}$, which sum to the
support unit for each $x$. A parent POVM then produces a
local-hidden-state decomposition by undoing the compression,
and conversely the decomposition yields a parent POVM.
This state-dependent normalization is not the same operation as
L\"uders conditioning, even though both contain square roots.
Quantitative inequalities among incompatibility, steering and
nonlocality depend on the noise convention
\cite{SEA-QuantSteering}. Robustness optimization
\cite{SEA-Robustness} uses semidefinite feasible parent
measurements and dual witnesses, not an equality theory for
arbitrary SEAs. Incompatibility-breaking channels
\cite{SEA-BreakChannels} illustrate the role of composition and
convex noise: a channel can collapse a resource by changing the
measured effects, which cannot justify recovering compatibility
of pre-channel tests.

Sequential protocols also underlie universal measurement-based
computation with memories \cite{SEA-MBQC}. That construction
uses graph-state generation, local measurements and a
specified entangling hardware architecture; it does not give
a lower bound for arbitrary sequential-word decision problems.
The classical-memory restrictions in \cite{SEA-MemoryRemote}
depend on the declared simulation and thermodynamic assumptions.
These results illustrate the usefulness of sequential structure,
but they do not identify abstract SEA products with quantum
circuits or settle computational separation conjectures.

\section{Research agenda: exact residual problems rather than repeated uniqueness claims}
The finite-EJA classification in Section~11 settles the prior broad
question of continuous higher-rank phase assignments, in fact without
first-coordinate continuity when sharp compressions are prescribed.
It is therefore removed from the open list. The JBW reconstruction
settles the singular boundary and supplies an extra inequality test.
The following residual questions specify what remains and how a new
proof could change the theory.

\begin{problem}[Are all JBW phase families automatically admissible?]
For an arbitrary JBW-algebra, does a phase family satisfying
(2.2)--(2.3), defined on all positive invertibles, necessarily
satisfy the pairwise unequal-limit condition (5.3)?
\end{problem}
The finite case is closed by the trace inequality (3.3). The obstacle
in general is not extension from invertibles to singular effects:
that is already proved by exact corner consistency. The missing
step is a replacement for the faithful finite trace Peirce argument
that works in arbitrary factors, including diffuse and non-semi\-finite
ones. For finite JBW factors with a faithful normal associative trace
one may attempt to extend the inner-product support estimate by
spectral approximation, but this needs a precise proof of phase
invariance of the trace and of the equality case. In general a
candidate proof cannot silently assume a trace on a type~III factor.
A negative answer must exhibit phase data satisfying every commuting
multiplicativity and fixation condition, with an actual unequal
Jordan pair whose limit values coincide. Such a construction would
refute the automatic admissibility claim but would not refute
the JBW characterization with (5.3).

\begin{problem}[Restricted invertible tests in a diffuse spectrum]
On $B(\ell^2(\mathbb N))_{\rm sa}$, suppose a convex SEA with
prescribed sharp compressions agrees with the standard product for
every positive invertible effect of the form $\lambda I+K$ with
$K$ finite rank and every second input. Does agreement follow on the
entire invertible carrier without first-argument norm continuity?
\end{problem}
The question separates finite-rank perturbations of scalars from
positive invertible effects with arbitrary essential spectrum. The
two-orbit finite-dimensional result above is already solved. Normality
in the second coordinate does not imply continuity in the first.
For a compact perturbation, finite-rank approximation in norm is
available, but for general essential spectrum it is not. An appropriate
route must derive phase constraints through the full commuting
cocycle and consistency with all finite-rank probes, including diffuse
spectral subspaces, or exhibit a genuinely nontrivial phase family
meeting those constraints. Theorem~\ref{thm:jbw} eliminates the need to
separately solve the singular case once the full invertible family is
identified. The claim is a precise research question, not a certified
literature-open status.

\begin{problem}[Projectionless JB intervals]
Classify convex SEA operations on a fixed unital projectionless
JB effect interval, under exactly stated spectral or order-unit
conditions weaker than a full set of sharp compressions. In
particular, can the invertible positive-order-isomorphism
method be completed without adjoining spectral projections that
do not belong to the carrier?
\end{problem}
On a JBW-algebra the proof of operator commutation uses spectral
projections and exact corner comparisons. A projectionless model
deletes that tool, so the same formula applied in a bidual does
not prove that the resulting operation restricts to the original
JB carrier. A useful intermediate result would classify
order-continuous products that admit a normal extension to the
bidual, but it must then prove either that such extension is
automatic under the original assumptions or exhibit a failure.
The JBW theorem alone does not resolve this question.

\begin{problem}[Ambient sequential gluing]
Given a finite tree of specified unital ordered subspace intervals
inside a fixed finite-dimensional ambient cone, with prescribed
local convex sequential products and their shared sharp compressions
agreeing on every overlap, characterize existence of a convex SEA
on the ambient interval extending these products exactly.
\end{problem}
One should not replace the ambient carrier by an unrelated
tensor model. Positive extension of a single left map is only a
necessary step. For every local and cross-block left input,
the left map must preserve all relevant effects and satisfy
the common-commuter and commuting-associativity laws. The first
proof obligation is to identify a cross-block extension principle
stable under composition and the required sharp corner retractions.
Tree coherence of chosen unitary transport is a useful special
case, but tree geometry alone does not supply a common family of
positive left actions. A satisfactory theorem must quantify all
left inputs rather than just those in the supplied charts.

\subsection{An unbounded delay phenomenon in fixed dimension}
A uniform bound on the first distinguishing support-word length
depending only on dimension and alphabet size is false. Let $H=\mathbb
R^2$, $A=\operatorname{diag}(1,1/4)$, and take the rank-one input
projection onto $(1,1)$. Its range after $n$ repetitions of the
standard product with $A$ is the line spanned by $(1,2^{-n})$.
Choose the target projection onto $(1,2^{-N})$ in one model
and onto $(0,1)$ in the other. These targets are observation labels external to the driving alphabet; neither is a permitted left-action letter. Thus every word is a repetition of the single generator. Use the same generator and input
in both. Containment holds in the first model if and only if $n=N$,
and never in the second model. All entries of the generator,
input and targets are rational for each integer $N>0$. Thus the
first distinguishing word length can grow arbitrarily even
in dimension two with one generator; the varying target data is
essential. The finite scalar observation bound is not contradicted.

For a fixed named target $T$, containment
$\operatorname{ran}(K_w C^{1/2})\subseteq\operatorname{ran}T$
is equivalent to $P_T^\perp K_w C^{1/2}=0$, a linear test with
fixed $P_T,C$. Accordingly whether every word satisfies
containment is decided by span stabilization. This does not
decide whether some word satisfies it while a second model does
not. The preceding counterexample (with targets not allowed as driving letters) invalidates dimension-only
delay bounds for the latter task.

\begin{proposition}[One driving letter: effective data-dependent bound]
Let $K$ be a real symmetric positive semidefinite rational matrix
with $K\le I$, and let $C,T$ be rational orthogonal projections.
There is an effective decision procedure for existence of $n\ge0$
with $\operatorname{ran}(K^n C)\subseteq\operatorname{ran}T$ and
$K^nC\ne0$. The two-model version with this condition in one
model and its negation in another is also decidable.
\end{proposition}
\begin{proof}
The $n=0$ case is tested separately using the rational matrices.
For $n\ge1$, $K^nC=0$ iff $KC=0$, because all positive powers
of a positive semidefinite matrix have its same kernel.
Let $E_\lambda$ be the spectral projection corresponding to a
strictly positive distinct eigenvalue $\lambda$ of $K$.
These eigenvalues and spectral projections are exactly computable
real algebraic data: the projection onto one distinct eigenvalue
is the interpolation polynomial of $K$ taking value one there
and zero at the other distinct eigenvalues. The containment test
is $S_n=(I-T)K^n C=0$. Each entry of $S_n$ has the finite expansion
\[
(S_n)_{ij}=\sum_{\lambda>0}c_{ij,\lambda}\lambda^n,\qquad
c_{ij,\lambda}=((I-T)E_\lambda C)_{ij}.
\]
If all coefficients in all entries vanish, containment holds for
every $n\ge1$. Otherwise choose one entry with a nonzero
coefficient and let $\mu$ be its largest positive base with
nonzero coefficient $c_\mu$. For every other nonzero term
$\lambda<\mu$, the ratio $\lambda/\mu$ is a positive real algebraic
number strictly below one. Compute a rational $r<1$ bounding these
ratios above and a rational $M$ bounding $\sum_{\lambda<\mu}|c_\lambda|$
above, and a positive rational $c<|c_\mu|$.
A finite integer search produces $N$ with $Mr^N<c/2$.
For $n\ge N$ the chosen entry is nonzero because
\[
\left|\sum_{\lambda<\mu}c_\lambda(\lambda/\mu)^n\right|
<|c_\mu|/2.
\]
Here empty lower terms cause no difficulty, and $N=1$ suffices
when there are none. Thus the containment answer is eventually
constant, with an effectively computable threshold. Test
$n<N$ by exact rational powers. Nonzero-output status is already
constant for $n\ge1$, so the conjunction has the same eventual
description. For two models take the larger threshold, compare
the two tail truth values and test every smaller index.
\end{proof}
This is an elementary consequence of real-algebraic positive
spectral decomposition and dominant-root bounds, not a general
multi-letter semigroup theorem or a novelty claim. It shows directly
why the unbounded-delay example is compatible with decidability:
the threshold depends on the finite rational input data.

\begin{problem}[Reachability of a prescribed support]
For standard finite-dimensional real matrix SEA models, take
positive semidefinite rational matrices $K_1,\ldots,K_m\le I$ with $m\ge2$
as the square roots of named effects, and rational input and target
orthogonal projections $C,T$. Is there an effective decision
procedure, uniform in these finite rational inputs and dimension,
for existence of a word $w$ with
$\operatorname{ran}(K_w C)\subseteq\operatorname{ran}T$ and
$K_w C\ne0$? In a two-model version require this condition
in one model and its negation in the second.
\end{problem}
No dimension-and-alphabet-size-only finite bound can decide the
two-model version, as just proved. The positive-contraction
restriction on the generators is important: reductions from
general matrix semigroup problems need not preserve it. A
solution could either give a uniform algorithm respecting the data
encoding or a direct undecidability reduction that uses only
positive selfadjoint factors. One may compose multiple factors
to encode a general transition, but a faithful reduction must
also prevent false accepting words with incorrect factor order.
Neither scalar observational equality nor a single finite-rank
countermodel solves this reachability problem. Its literature-open
status is proposed for further source verification, rather than
asserted.

\section{Conclusions and theorem-status map}
\begin{center}
\begin{tabular}{p{.29\linewidth}p{.30\linewidth}p{.30\linewidth}}\hline
Framework & Established result & Residual question\\\hline
Finite carrier & Boolean; weakened MV obstruction & General guarded presentation theory\\
Normal SEA & Three types; unique roots & Classification outside normality\\
Prescribed-sharp finite EJA & Exact phase parameters (independently checked) & Carrier reconstruction for general convex SEA\\
Prescribed-sharp JBW & Unique cutoff extension with extra test (independently checked) & Automatic pairwise phase admissibility\\
Concrete instruments & State update, compatibility and disturbance distinct & Ambient extension and complete product reconstruction\\
Bounded matrix words & Linear observational bound, fixed-dimension semialgebraic theory & Rational support reachability\\\hline
\end{tabular}
\end{center}
The common methodological principle is to verify the assumptions
that make a product canonical. An interval representation fixes
the additive order but not the product. A standard embedding
retains operator structure but may discard phase choices.
Finite-dimensional classification is not a proof in arbitrary
SEAs, and categorical or locally tomographic reconstruction
requires more than the bare axioms. The five operational contexts
explain why these distinctions concern actual measurable data,
not merely syntactic preferences.

This survey includes the FRT013 result with complete
derivation and explicit finite-dimensional and JBW scopes.
The author has approved public distribution of this version,
including the complete FRT013 proof, under CC BY 4.0. It does not assert that a conjecture on
all convex SEAs has been fully settled. Other research questions
are proposed without claiming verified novelty; the literature
review is a targeted technical audit of the cited primary
theorem/proof passages, not a claim that every page of every
article was exhaustively reviewed.

\end{document}